\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Classical SVP in Time 2\string^\{0.4065n + o(n)\}},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={Binary quotients and sparse Fourier recovery},
  pdfkeywords={Shortest vector problem, Euclidean lattices, Fourier analysis, lattice algorithms}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\e}{\mathrm e}
\newcommand{\ex}{\mathrm e_{1}}
\newcommand{\gh}{G}

\newcommand{\AAa}{\mathcal A}
\newcommand{\prb}{\mathbb P}

\newcommand{\eqn}[1]{\eqref{#1}}

\begin{document}
\title{\texorpdfstring{Classical SVP in Time $2^{0.4065n + o(n)}$}{Classical SVP in Time 2\string^\{0.4065n + o(n)\}}}
\subtitle{Binary quotients and sparse Fourier recovery}
\titlerunning{Classical SVP in Time $2^{0.4065n + o(n)}$}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{15 December 2026}
\maketitle

\begin{abstract}
We propose a randomized classical algorithm for the exact Euclidean shortest
vector problem on arbitrary rational lattices of rank $n$. The time and space
bounds are $2^{0.40641n+o(n)}$ and $2^{0.395592n+o(n)}$, respectively, up to
polynomial factors in the input length. A single Fourier level already gives
time $2^{0.40730n+o(n)}$ and space $2^{0.39340n+o(n)}$.

The seven-level construction can use just one chain of shifted dual
lists. We prove a simultaneous bound on all hash buckets, then separate
colliding points by polynomial measurements on the same list. This
removes recursive amplification without changing the exponential rates.

We also reduce further time improvements to locating large Fourier
coefficients of sparse nonnegative integer inputs. A truly sublinear
algorithm for one fixed promise problem would improve the limiting
exponent $0.40640576734\ldots$. A separate binary construction uses
real derivatives to recover a shortest vector up to sign. It leads
to a list problem for two binary words and a common matrix, with
a conditional time exponent of $0.399456$. It suffices to approximate
sums of products of Walsh coefficients grouped by their common prefix.
The fast evaluation problem remains open. The proofs await independent
review.
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}
Given a basis of a rank-$n$ lattice $L$, the exact Euclidean shortest vector
problem (SVP) asks for a nonzero vector in $L$ of minimum Euclidean norm.
We consider classical randomized algorithms on arbitrary rational input bases.

\begin{theorem}[Proposed]\label{thm}
For every pair $(T,\sigma)$ in the last three rows of Table~\ref{tab:cost},
a classical randomized algorithm solves exact Euclidean SVP in rank $n$ with
success probability at least $2/3$, time $2^{Tn+o(n)}\poly(B)$ and space
$2^{\sigma n+o(n)}\poly(B)$, where $B$ denotes input bit length.
For every fixed $\varepsilon>0$ the pair
$(0.40640576734\ldots+\varepsilon,\tfrac12\log_2(2\e/\pi))$
also suffices, with the time constant specified in Section~\ref{sec:limit}.
\end{theorem}

\begin{table}[htbp]
\caption{Classical worst-case bounds. Entries for HKKL are rounded up. Theorem~\ref{chain} uses one hash per Fourier level.}\label{tab:cost}
\centering
\begin{tabular}{@{}lrrr@{}}
\toprule
Construction & Fourier levels & Time $T$ & Space $\sigma$\\
\midrule
HKKL, spherical filters \cite{hkkl}&0&0.408817&0.2594\\
HKKL, batched correlation search \cite{hkkl}&0&0.408503&0.2594\\
\midrule
Gradient decoding &1&0.40849&0.390410\\
Gradient decoding &1&0.40730&0.393400\\
Recursive gradient decoding &7&0.40641&0.395592\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Strategy.}
Hhan, Kim, Kim and Laarhoven (HKKL) \cite[Sections 6--7]{hkkl} search two
lists for a pair with a shortest difference. Hhan \cite[Eq.~(35)]{hhan}
also uses Fourier evaluation on coset labels. Here we invert weighted
coset sums to identify individual lattice points. Our most time-efficient
choice has a higher space cost than HKKL. The three schedules use ordinary FFTs and require no fast matrix multiplication.
The binary variant replaces complex transforms at the first level
by additions and subtractions.

If a shell has volume $2^{mn+o(n)}$ times the lattice determinant, a
transform of length $2^{Tn+o(n)}$ leads to a dual shell of exponent
$m'=T+\log_2(\e z)-m$. The parameter $z$ controls the product of the
two radii. Both the scalar Fourier signal and the vector signal have
the same exponential scale. The squared scalar signal is
$2^{-d(z)n+o(n)}$, and $m'>d(z)$ suffices for recovery.
A suitable choice of $z$ makes $m'<m$ as well. This lets us build each
dual list by the same method until a direct sieve is cheap enough.

\paragraph{Guide to the results.}
Sections 2--9 give the time and space analysis by independent repetitions.
Section~\ref{sec:chain} removes branching in the Fourier recursion.
Section~\ref{sec:peak} gives sufficient guarantees for sparse transforms.
Section~\ref{sec:binary} proves the binary variant and
Table~\ref{tab:binary} gives explicit targets below $0.4$.
Section~\ref{sec:binprod} replaces the binary list problem by a
specific computation on sparse signed inputs. For two inputs it would
suffice to estimate $N^{0.876+o(1)}$ inner products of groups of
$N^{0.124+o(1)}$ Walsh coefficients in time $N^{0.876+o(1)}$.
Section~\ref{sec:weak} studies weak planted signals and proves a sharp
dimension bound for a restricted class of binary tests.
Section~\ref{sec:direct} proves a $0.40850007966\ldots$ barrier for a
specific cost model for direct pair searches. Section~\ref{sec:colors}
gives an alternative reduction to equal-colour correlations and explains
a consequence of its approximation hypothesis for exact string matching.

\section{Scales and the Fourier transform of a shell}
Work in the real span of the input. All logs are base two except $\ln$. For a full-rank lattice $M$ put
\[
 g_M=(\det M)^{1/n},\qquad \gh_M=g_M\sqrt{n/(2\pi\e)},\qquad
 \rho_s(M)=\sum_{x\in M}\exp(-\pi\norm{x}^2/s^2).
\]
Write $V(R)$ for the volume of the Euclidean $n$-ball of radius $R$. By Stirling's formula, $V(R)/\det M=(R/\gh_M)^n/\sqrt{\pi n}\,(1+O(1/n))$. Let
\[
 \AAa_U=\{y:(1-n^{-2})U\le\norm{y}\le U\},\quad
 f_U=\mathbf 1_{\AAa_U}/\vol(\AAa_U),\quad K_U=\widehat f_U .
\]
Our convention is $\ex(t)=\exp(2\pi i t)$, $\widehat f(x)=\int f(y)\ex(-\ip{x}{y})\,dy$.
We use the continuous extension to the endpoints of
\[
 s(z)=\sqrt{1-4z^2},\qquad
 d(z)=\frac{1-s(z)-\ln(2/(1+s(z)))}{\ln 2},\quad 0<z<1/2.
\]

\begin{lemma}\label{kernel}
For $w=2\pi U\norm{x}/n$ in a compact subinterval of $(0,1/2)$,
$K_U(x)>0$ for large $n$ and
\begin{equation}\label{sig}
                       K_U(x)^2=2^{-d(w)n+o(n)} .
\end{equation}
For $w>0$ one has the global bound
\begin{equation}\label{tail}
 |K_U(x)|^2\le \poly(n)(\e w)^{-n}\min(1,w^{-1}).
\end{equation}
For any fixed $c<1/2$, uniformly on $0\le w\le c$,
$|K_U(x)|^2\le\poly(n)\exp(-nw^2)$.
\end{lemma}

\begin{proof}
The normalized transform of a ball at $t=2\pi U\norm{x}$ is
$F_n(t)=\Gamma(1+n/2)(2/t)^{n/2}J_{n/2}(t)$, with $F_n(0)=1$. The corresponding sphere transform is $F_{n-2}(t)$. The shell transform averages the latter over arguments $[(1-n^{-2})t,t]$ with positive radial weights. For $0<v<1$ Debye's expansion \cite[10.19.3, 10.20]{dlmf} gives, locally uniformly,
\[
 J_\nu(\nu v)=\frac{\exp(\nu(\sqrt{1-v^2}+\ln(v/(1+\sqrt{1-v^2}))))}
 {\sqrt{2\pi\nu}(1-v^2)^{1/4}}\,(1+O(1/\nu)).
\]
Stirling's formula gives \eqn{sig}. For \eqn{tail} subtract the two ball transforms with their volume weights. Normalizing costs only a polynomial factor. Schläfli's formula \cite[10.9.6]{dlmf} gives $|J_\nu(t)|\le 2$ for $\nu\ge1$ and $O(t^{-1/2})$ for $t\ge 2\nu$. Indeed, on $[\pi/4,3\pi/4]$ the phase has second derivative of magnitude $\gg t$, elsewhere its first derivative has magnitude $\gg t$, and the nonoscillating integral is $O(1/t)$.

Finally $\sqrt{t}J_{n/2}(t)$ is positive up to $cn$ for large $n$ by its differential equation, since it starts positive and increasing and remains convex while positive there. Integrating $(t^{n+1}F_n')'=-t^{n+1}F_n$ gives monotonicity and $-F_n'(t)\ge tF_n(t)/(n+2)$. Integrate once more and use the two ball formula.
\qed\end{proof}

\subsection{One weight for all coordinates}
Let $\alpha=1-n^{-2}$ and set
\[
 W(r)=(r^2-\alpha^2)(1-r^2)\mathbf1_{[\alpha,1]}(r),\qquad
 Z=n\int_\alpha^1 r^{n-1}W(r)\,dr=\Theta(n^{-5}).
\]
For a parent radius $R$ and dual radius $U=zn/(2\pi R)$ define
\[
 f(y)=\frac{W(\norm{y}/U)}{V(U)Z},\qquad
 f_i(y)=\frac{\partial_i f(y)}{2\pi i_{\rm c}R}\quad(1\le i\le n),
 \qquad K=\widehat f ,
\]
where $i_{\rm c}=\sqrt{-1}$. These weights use exactly the same annulus.
We take derivatives almost everywhere. The taper vanishes on both boundaries,
so integration by parts gives
\begin{equation}\label{gradient}
                   \widehat f_i(x)=(x_i/R)K(x).
\end{equation}
All $n+1$ weights have absolute value at most
$\poly(n)/\vol(\AAa_U)$ and their squared $L^2$ norms sum to at most
$\poly(n)/\vol(\AAa_U)$, since $RU=\Theta(n)$.

\begin{lemma}\label{taper}
For $\norm{x}/R=1+O(n^{-2})$ and fixed $0<z<1/2$, the scalar signal satisfies
$|K(x)|^2=2^{-d(z)n+o(n)}$. Uniformly for $w=2\pi U\norm{x}/n>0$,
\begin{equation}\label{gradtail}
 (1+\norm{x}^2/R^2)|K(x)|^2
       \le \poly(n)(\e w)^{-n}\min(1,w^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
The first claim follows by positive radial averaging as in Lemma~\ref{kernel}.
For the second, put $H_v(r)=(v^2-r^2)_+$. Direct expansion gives
\[
 W=(1-\alpha^2)(H_1+H_\alpha)-H_1^2+H_\alpha^2 .
\]
For $k=1,2$ the normalized transform of $H_v(\norm{y}/U)^k$ is
$F_{n+2k}(2\pi Uv\norm{x})$ by slicing the $(n+2k)$-ball. Its unnormalized
mass is at most $V(U)$. By the Bessel bound used for \eqn{tail}, the
squared normalized transform is bounded by
$\poly(n)(\e w)^{-n}w^{-2k}\min(1,w^{-1})$ for $w\ge1/\e$.
Here $v^{-n-2k}=O(1)$. The extra inverse powers absorb
$1+(w/z)^2$. For smaller $w$, use $|K(x)|\le1$.
\qed\end{proof}

\section{Fourier recovery with one dual list per trial}\label{sec:hash}
A call takes a lattice $M$, a shift $t$ and a radius $R$. Its goal is
to find all $x=t+\ell$ in $\AAa_R$, with $\ell\in M$. At the first
call we need only recover a fixed unknown shortest vector. For fixed
$0<T-\sigma<\sigma$ choose distinct primes
\[
 p_1\in[2^{\sigma n},2^{\sigma n+1}],\qquad
 p_2\in[2^{(T-\sigma)n},2^{(T-\sigma)n+1}],\qquad p=p_1p_2 .
\]
Sample $a$ modulo $pM^*$ by choosing its residues independently and
uniformly among the nonzero elements of $M^*/p_i M^*$ for $i=1,2$.
Put
\begin{equation}\label{transition}
 h(\ell)=\ip{a}{\ell}\bmod p,\qquad
 N=\ker h,\qquad D=N^*=M^*+\Z a/p .
\end{equation}
The map is onto by the Chinese remainder theorem. Thus $\det D=1/(p\det M)$.
For $R/\gh_M=2^{m+o(1)}$ the child radius $U=zn/(2\pi R)$ gives
\begin{equation}\label{rec}
                   U/\gh_D=2^{m'+o(1)},\qquad m'=T+\log_2(\e z)-m .
\end{equation}

\subsection{From one list to a vector of Fourier coefficients}
Choose $u$ uniformly modulo $M^*$, independently of $a$. Every point of
$(u+D)\cap\AAa_U$ has a unique label $j\bmod p$ with
$y-u\in ja/p+M^*$. For the vector of weights $\mathbf f=(f,f_1,\ldots,f_n)$,
compute
\begin{align}
 A_j&=\det(M^*)\sum_{y\in u+ja/p+M^*}\mathbf f(y)\ex(-\ip{t}{y}),\notag\\
 B_b&=\frac1p\sum_{j=0}^{p-1} A_j\ex(-bj/p)
       =\sum_{\substack{\ell\in M\\ h(\ell)=b}}
          K(t+\ell)\bigl(1,(t+\ell)/R\bigr)\ex(\ip{\ell}{u}).\label{hash}
\end{align}
Periodize $\mathbf f(y)\ex(-\ip{t}{y})$ over $M^*$ and take its Fourier
series. Equation \eqn{gradient} gives the identity in $L^2$ in $u$.
Only the finite sums on the left are evaluated. If a listing call reduces
$u$ modulo $D$, restore the original label when forming $A_j$.

\subsection{Reading coordinates}
Suppose the total error vector from the other terms in bucket $h(\ell)$
has norm at most $\epsilon |K(x)|$, where $x=t+\ell\in\AAa_R$ and
$\epsilon=2^{-\kappa n}$ for a fixed $\kappa>0$. Write the result as
$(B^{(0)},B^{(1)})$ with a scalar and an $n$-vector. Then
\[
 \widetilde x=R\operatorname{Re}(B^{(1)}/B^{(0)}),\qquad
 \norm{\widetilde x-x}\le 2R\epsilon/(1-\epsilon).
\]
To recover $\ell$ exactly, round the inner products of $\widetilde x-t$
with the vectors of a short basis of $M^*$ to the nearest integers and solve
the resulting linear equations. We give the basis bound below. Check every
decoded candidate by its lattice coordinates and exact squared norm.
Discard invalid candidates and buckets with an unusably small denominator.
A threshold $2^{-n}$ suffices since $d(z)<1$.

\subsection{Processing a transform in blocks}\label{sec:blocks}
Store the child list as labelled points, without allocating an array of
length $p$. For $b_0=0,\ldots,p_2-1$ compute a separate block of outputs.
Fold the list into $p_1$ entries, then take a $p_1$-point FFT,
\[
 C_i=\sum_{j\equiv i\bmod p_1} A_j\ex(-b_0j/p),\qquad
 B_{b_0+p_2 r}=\frac1p\sum_{i=0}^{p_1-1} C_i\ex(-ri/p_1).
\]
These identities are exact. All vector components use the same list.
If it has at most $p_1$ points, rereading it in every block costs at most
$p_1p_2=p$ point visits. Including the FFTs and verification, the cost is
$p\poly(n,B)$ time and $p_1\poly(n,B)$ workspace. The same transform
length $p$ would require a larger array if evaluated in one piece.

\section{Noise, inevitable collisions and complete lists}
We call a lattice controlled if $\rho_{g_M}(M)\le n^{O(1)}$, with fixed polynomial bounds chosen for the finitely many levels. This implies $\lambda_1(M)\ge g_M/n^{O(1)}$ by summing over multiples of a shortest vector. Poisson summation gives the same control for $M^*$. Define the total energy
\[
                        E(M,t,U)=\sum_{\ell\in M}(1+\norm{t+\ell}^2/R^2)|K(t+\ell)|^2 .
\]
\begin{lemma}\label{recovery}
Suppose $M$ is controlled, $R/\gh_M=2^{m+o(1)}$, and
\begin{equation}\label{energy}
 E(M,t,U)\le 2^{(T-m'+\delta)n+o(n)},\qquad m'>d(z)+\delta+2\kappa
\end{equation}
for fixed $\delta,\kappa>0$. With exact child lists, the failure probability
for each prescribed point of the requested shell in one trial is at most
$2^{-(m'-d(z)-\delta-2\kappa)n+o(n)}$, apart from basis reduction failure.
For uniform $t\bmod M$, the energy bound fails with probability at most
$2^{-\delta n+o(n)}$.
\end{lemma}
\begin{proof}
Fix $x=t+\ell$ in the target shell. Given $h$, the expected squared norm
of the error in bucket $h(\ell)$ over $u\bmod M^*$ is precisely the sum
of the energy terms for $\ell'\ne\ell$ with the same hash. This follows
by Parseval in \eqn{hash}. For $\ell'-\ell$ outside $p_1 M\cup p_2 M$ the
collision probability is
\[
           \prod_{i=1}^2\frac{p_i^{n-1}-1}{p_i^n-1}\le\frac1p.
\]
For $\ell'-\ell\in p_iM\setminus\{0\}$ the distance from $x$ is at least
$p_i\lambda_1(M)$. In each annulus of distances
$[2^j p_i\lambda_1(M),2^{j+1}p_i\lambda_1(M))$ the packing bound gives
at most $(C2^j)^n$ points. For large $n$ their norms are at least half the
lower distance bound. By \eqn{gradtail} the sum is at most
$(n^{O(1)}/p_i)^n\sum_{j\ge0}2^{-j}=2^{-\Omega(n^2)}$. Thus the mean squared
error is bounded by
\[
             E(M,t,U)/p+2^{-\Omega(n^2)}
                       \le 2^{(-m'+\delta)n+o(n)} .
\]
Apply Markov's inequality at $\epsilon^2|K(x)|^2$ using Lemma~\ref{taper}.

To justify the rounding, apply \cite[Theorem 2.9]{hkkl} to $M^*$ with
block size $\lceil n/\log_2 n\rceil$, then size-reduce. The largest
Gram--Schmidt length is at most $2^{O(\log^2 n)}\lambda_n(M^*)$ with high
probability, and size reduction increases this bound on actual lengths by
at most a polynomial. Transference gives $\lambda_n(M^*)\le n/\lambda_1(M)$.
Thus the error in every inner product is at most
$2^{-\kappa n+O(\log^2 n)}$, which suffices for exact rounding. Reduction
costs $2^{o(n)}$ and the failure probability may be made $2^{-n}$.

Finally tiling and Plancherel give
\begin{equation}\label{shift}
 \E_t E(M,t,U)=\frac{\|f\|_2^2+\sum_i\|f_i\|_2^2}{\det M}
       \le \frac{\poly(n)}{\det M\cdot\vol(\AAa_U)}
       =2^{(T-m')n+o(n)} .
\end{equation}
Apply Markov's inequality once for the whole shifted lattice.
\qed\end{proof}
\noindent The same step solves the shifted listing problems it creates. Each child
shift is uniform modulo $D$ because $M^*\subseteq D$. Orthogonality in the
parent uses uniformity modulo $M^*$.

\section{Preparing the input and preserving control}
Let $L$ be the input. Take a guess $R$ with $\lambda=\lambda_1(L)\in[(1-n^{-2})R,R]$. Standard LLL bounds and a geometric grid supply polynomially many guesses. All subsequent estimates in this section concern a correct guess. We use \cite[Proposition 1.1]{hkkl} in the form
\begin{equation}\label{hcount}
  \#\{0\ne v\in L:\norm{v}\le r\lambda\}
       \le 2^{\beta n+o(n)}r^n,\qquad
  \beta=\tfrac12\log_2(2\e/\pi)=0.3955994557\ldots .
\end{equation}
Put $m_0=0.395600$ and $g_0=R\sqrt{2\pi\e/n}\,2^{-m_0}$. Choose a prime $q_0$ between $\det L/g_0^n$ and twice that quantity, using a narrower rational window if needed. To see the interval grows exponentially, let $r\to\infty$ in \eqn{hcount} and use the volume asymptotic for lattice points. Extend $L$ by a uniformly random line in $(L/q_0)/L$, writing $L/q_0=\{x/q_0:x\in L\}$. The resulting $M$ satisfies $g_M\le g_0$, $R/\gh_M=2^{m_0+o(1)}$, and contains the target.

\subsection{Fine-grid estimates}
For each nonzero coset the inclusion probability is $(q_0-1)/(q_0^n-1)\le q_0^{1-n}$. The covering radius of $L/q_0$ is at most $R\,2^{-\Omega(n)}$. Indeed, a shortest primitive dual vector $w$ cuts out a rank $n-1$ lattice of determinant $\norm{w}\det L$ and minimum at least $\lambda$. Applying \eqn{hcount} in rank $n-1$ at large radius gives
\[
 \norm{w}\det L\ \ge\ V_{n-1}(\lambda)\,2^{-\beta(n-1)-o(n)}.
\]
Use the transference bound $\mu(L)\lambda_1(L^*)\le n/2$ and $m_0>\beta$. Here $V_k$ denotes $k$-dimensional ball volume. Consequently the expected number of new points within distance $rR$ of zero is at most $V((r+2^{-\Omega(n)})R)/\det M$, by assigning Voronoi cells to the fine grid. For $r\ge1/n$ this is at most $\poly(n)(2^{m_0}r)^n$. Below $1/n$ the entire expected count is $2^{-\Omega(n\log n)}$.

Adding the old points gives the same bound on the expected nonzero count for $r\ge1/n$. Integration against the decreasing Gaussian at width $g_0$ gives $\E\rho_{g_M}(M)\le\poly(n)$, since $\int_{\R^n}\exp(-\pi\norm{x}^2/g_0^2)\,dx=g_0^n$. For the initial $U$, sum \eqn{gradtail} on annuli in $r$ with ratio $1+1/n$. The $r^n$ cancels and the last factor in \eqn{gradtail} makes the outer sum converge. The origin contributes one. Thus
\[
            \E E(M,0,U)\le 1+\poly(n)(2^{m_0}/(\e z))^n .
\]
Here $m_0-\log_2(\e z)=T-m'>0$. Markov gives both control and \eqn{energy} with high probability. At the end keep only nonzero vectors belonging to $L$.

\subsection{Every later step}
With $N,D$ as in \eqn{transition} put $s=p^{1/n}g_M$.
Split the sum into regular and exceptional residue classes, allowing
overcounting. Poisson summation and monotonicity of $\rho_s(M)/s^n$ give
\[
 \E_h\rho_{g_D}(D)=\E_h\rho_s(N)
 \le \rho_{s/p_1}(M)+\rho_{s/p_2}(M)+p^{-1}\rho_s(M)
 \le 3\rho_{g_M}(M).
\]
Polynomial slack suffices for a fixed number of levels.

\section{A sieve with two midpoint radii}\label{sec:variance}
Consider the last Fourier step $M\to D$. In this and the following section
we allow a total modulus exponent $\tau=\log_2(p)/n+o(1)\in[0.4064,0.532]$.
Normally $\tau=T$. A conditional application below uses two distinct hash
coordinates with a larger total exponent. Both prime factors must have
positive fixed exponents. The final shell radius $S=U$ satisfies
$S/\gh_D=2^{c+o(1)}$, $0.3775\le c\le0.3934$.

\paragraph{Geometry.}
Use the following radii for the last midpoint, the two lists and the earlier
midpoints, respectively,
\begin{equation}\label{radii}
 P_f=\gamma\gh_D,\qquad X=\sqrt{P_f^2+S^2/4},\qquad
 P_i=(\sqrt3/2)X,\qquad \gamma=1.0001 .
\end{equation}
We have $S>X$, $P_f<P_i<1.037\gh_D$ for large $n$. Thus for
$P\in\{P_f,P_i\}$ the midpoint shell satisfies
\begin{equation}\label{pop}
          \vol(\AAa_P)/\det D=(P/\gh_D)^{n+o(n)}
                         \ge 2^{0.00014 n}.
\end{equation}
Using radius $X$ for the internal lists reduces their size. We use uniform, untapered midpoint shells in this sieve.

\begin{lemma}\label{variance}
For controlled $M$, except with probability $2^{-\Omega(n)}$ over the last hash, the relative variance of the number of points of a uniformly shifted $D$ in each $\AAa_P$ is $2^{-\Omega(n)}$. The bound then holds for every superlattice of $D$.
\end{lemma}
\begin{proof}
By Fourier expansion the relative variance is $\sum_{x\in D^*\setminus\{0\}} |K_P(x)|^2$. Dual inclusion gives the second claim. Since $D^*=N$, averaging over the last hash bounds the first expression by
\begin{equation}\label{var}
       p^{-1}\sum_{x\in M\setminus\{0\}} |K_P(x)|^2
                         +\sum_{i=1}^2\sum_{x\in p_iM\setminus\{0\}} |K_P(x)|^2.
\end{equation}
The second term is $2^{-\Omega(n^2)}$ as in Lemma~\ref{recovery}, since $P\gh_M=\Theta(n)$. For the first term, let $r=\norm{x}/\gh_M$ and $a_n=2\pi\e P\gh_M/n$.
Then $w=2\pi P\norm{x}/n=a_n r/\e$ and
\[
 a_n=(P/\gh_D)p^{-1/n},\qquad a=\lim a_n,\qquad a/\sqrt{\e}<0.475.
\]
Control at $g_M$ gives the following cumulative counts, with the polynomial factor uniform in $r$,
\begin{equation}\label{thetap}
 \#(M\cap B(r\gh_M))\ \le\ \poly(n)
 \begin{cases}
       \exp(nr^2/(2\e)),&0\le r\le\sqrt{\e},\\
       r^n,&r\ge\sqrt{\e}.
 \end{cases}
\end{equation}
For the second line take Gaussian width $r g_M/\sqrt{\e}$ and use Poisson monotonicity.

For $r\le 1/2$ use $|K_P|\le1$. For $1/2\le r\le\sqrt{\e}$ partition
into intervals of width $1/n$ and use Lemma~\ref{kernel}. Including $1/p$,
the natural logarithm per dimension is bounded above, up to $o(1)$, by the
maximum of
\[
 \phi(r)=-\tau\ln 2+\frac{r^2}{2\e}-(\ln 2)d(ar/\e).
\]
This function increases, since
$r\phi'(r)=r^2/\e-1+\sqrt{1-4a^2r^2/\e^2}>0$ by $4a^2<\e$.
The identity
\begin{equation}\label{penalty}
 d(z)-\log_2(\e z)=\frac{\operatorname{atanh}(s(z))-s(z)}{\ln 2}\ge0
\end{equation}
gives $\phi(\sqrt{\e})\le-\ln(2^\tau a)\le-\ln\gamma$.
For $r\ge\sqrt{\e}$ use \eqn{tail} and annuli of ratio $1+1/n$. The $r^n$
cancels, leaving at most $2^{o(n)}(2^\tau a)^{-n}$. Markov's inequality
proves the lemma simultaneously at both radii.
\qed\end{proof}

\section{Listing every point in the terminal shell}
We give the details needed to use the midpoint method of \cite[Sections 5--6]{hkkl} for full listing. Assume the good variance event of Lemma~\ref{variance} and control of $D$. Work first with unrestricted lists and count occurrences, including duplicates. Write
\[
 H=\{x:|\norm{x}/X-1|\le n^{-1/3}\},\qquad C=1/\det D .
\]
Choose a chain $D=D_0\subseteq\cdots\subseteq D_J$ of index $q=2^{\lceil n/\log_2 n\rceil}$ per step by cyclically halving basis vectors as in \cite[Lemma 5.5]{hkkl}. Take $J=\lceil 3(\log_2 n)^3\rceil$. Control gives $\lambda_n(D)\le n/\lambda_1(D^*)\le S\,n^{O(1)}$. With block size $k=\lceil n/\log_2 n\rceil$, the reduction of \cite[Theorem 2.9]{hkkl} costs $2^{o(n)}$ and bounds the largest Gram--Schmidt length by $\lambda_n(D)\,k^{n/k}$ before halving. Every basis vector is halved at least $\lfloor Jk/n\rfloor$ times, and its Gram--Schmidt length scales accordingly. Verify that nearest-plane cells at depth $J$ have radius at most $X/n$. Amplify reduction success by independent trials.

\subsection{Sampling and merging}
At depth $j$, the target first moment at each point of the requested translate in $H$ is $\ell_j=C\det D_j=q^{-j}$. Let $H^+$ enlarge $H$ by $X/n$ on both sides. At a leaf choose an integer $N_0$ between $C\vol(H^+)$ and $2C\vol(H^+)+1$ using an upper interval bound. Draw $N_0$ independent uniform points in $H^+$. Round to the requested translate, keep points in $H$, and thin by $C\vol(H^+)/N_0$. Each full rounding cell of a point in $H$ lies in $H^+$, so the first moment is exact and the second factorial moment is at most the product of first moments.

For shift $v$ at level $j$, sample $u$ uniformly modulo $D_{j+1}$. Make two independent calls given their shifts $u,u-v$ at depth $j+1$. For each pair $(x,y)$ keep $b=x-y$ if $b\in (v+D_j)\cap H$, $(x+y)/2\in\AAa_{P_i}$, and an independent coin succeeds with probability
\[
                            \alpha=\frac{q}{C\vol(\AAa_{P_i})}<1 .
\]
Make this decision once per occurrence pair. For a fixed admissible $b$, almost every midpoint $w\in\AAa_{P_i}$ gives both $w\pm b/2\in H$. Indeed the length identity $P_i^2+X^2/4=X^2$ leaves slack of order $X^2 n^{-1/3}$ for the cross term. Spherical concentration bounds the exceptional fraction by $\exp(-\Omega(n^{1/3}))$.

\subsection{Uniform moments at a fixed shift}
Let $A_b$ count occurrences at depth $j$. For all shifts and all admissible $b,b'$,
\begin{equation}\label{mom}
 (1-o(1))\ell_j\le\E A_b\le\ell_j,\qquad
 \E[A_b(A_{b'}-\mathbf1_{b=b'})]\le(1+o(1))\ell_j^2 .
\end{equation}
To verify the induction, write $V=\vol(\AAa_{P_i})$, $d=\det D_{j+1}$, and $L=Cd$. Before propagating child errors, the first moment is between $(1-\xi)\alpha L^2 V/d$ and $\alpha L^2 V/d=\ell_j$, with $\xi=\exp(-\Omega(n^{1/3}))$. The factor $V/d$ comes from the uniform shift of the midpoint translate.

For the second moment let $F$ be the upper factor in the child factorial bound. Distinct pairs sharing neither occurrence contribute at most
$F^2\alpha^2 L^4(1+\xi)(V/d)^2$.
Indeed each feasible midpoint count is dominated by the full count in a translate of $\AAa_{P_i}$, and Cauchy--Schwarz and Lemma~\ref{variance} bound their product. Sharing the left occurrence contributes at most $F\alpha^2 L^3 V/d=F\ell_j^2/(CV)$, since the two differences determine both right points given the left point. Sharing the right occurrence gives the same bound. The identical pair is excluded. Thus the new upper factor is at most $(1+\xi)F^2+2F/(CV)$, and the lower first-moment factor is squared and multiplied by $1-\xi$. Equation \eqn{pop} and $2^J\xi=o(1)$ prove \eqn{mom}.

The root has $\ell_0=1$, so by the second moment each fixed point of
$H$ in the requested translate appears with probability at least $1/2-o(1)$.
Repeating the tree $n^2$ times with the same requested shift and independent
internal randomness covers every such point with high probability by the
packing bound. Remove duplicates. This produces a complete list at radius $X$.

\subsection{The last join}
For the requested shift $v$ of $D$, take uniform $u\bmod D$ and form
two such lists on $u+D$ and $u-v+D$. Search for differences in $\AAa_S$
whose midpoint lies in $\AAa_{P_f}$. For a fixed $b\in(v+D)\cap\AAa_S$,
the possible midpoints are the points of $u-b/2+D$ in the final midpoint
shell for which both endpoints belong to $H$. The identity
$P_f^2+S^2/4=X^2$ leaves all but an $\exp(-\Omega(n^{1/3}))$ fraction
of midpoint volume feasible. As in the preceding moment argument, the mean
feasible count is at least $(1-o(1))\vol(\AAa_{P_f})/\det D$ and its second
moment is at most $(1+o(1))(\vol(\AAa_{P_f})/\det D)^2$.
Hence the probability of at least one representation is $1-o(1)$ uniformly
in $b$. Independent repetitions, say $n^2$, cover all points with high
probability. We retain only distinct points by exact comparison.

\subsection{Filter costs and storage}
For the work analysis the requested shift is uniform modulo $D$. At every
merge the two child shifts are independently uniform in their respective
common quotient, by reduction modulo the finer lattice and the map
$(u,v)\mapsto(u,u-v)$. For the final join the same assertion holds modulo
$D$. Internal occurrence lists have unconditional intensity at most $C$ by
\eqn{mom} and tiling, and so do the complete final input lists. Their joint
intensity is at most $C^2$. The expected length of each input list is at most
$C\vol(H)=2^{bn+o(n)}$, where
\[
         b=\tfrac12\log_2(\gamma^2+2^{2c-2})<0.259,\qquad
         \theta=1-2^{-2b}.
\]
Useful pairs have correlation $\rho+O(n^{-1/3})$ where $\rho=1/2$ internally
and $\rho=1-S^2/(2X^2)$ at the last join. At squared cap height $\theta$,
the spherical filters of \cite[Lemma 2.17]{hkkl} use
$K=(1-2\theta/(1+\rho))^{-n/2+o(n)}$ filters.

Apply a common random rotation and split the coordinates into blocks of dimension about $\sqrt n$. On each block generate $(1-2\theta/(1+\rho))^{-k/2+o(k)}$ independent cap centres in dimension $k$, and take their Cartesian product. A hit requires inner product at least $\sqrt\theta$ between the normalized block and its centre in every block. For a fixed useful pair, with probability $1-o(1)$ all block correlations differ from $\rho$ by $o(1)$, by concentration of projected norms of the two vectors and their sum. The two-cap probability per block is $(1-2\theta/(1+\rho))^{k/2+o(k)}$ by projecting to their span. A subexponential slack per block, e.g. allowing correlation deviations $n^{-1/10}$ and taking a factor $\exp(k n^{-1/12})$, covers the pair in all blocks with probability bounded away from zero. Repeat polynomially many independent rotations to make the miss probability $e^{-\Omega(n^2)}$.

A vector tests all centres per block in $2^{o(n)}$ time and enumerates its Cartesian product of hits. The fraction of $H$ in any fixed product filter is $(1-\theta)^{n/2+o(n)}$. Hence expected assignments and pair visits are at most
\[
 K\,2^{bn+o(n)}(1-\theta)^{n/2},\qquad K\,2^{2bn+o(n)}(1-\theta)^n .
\]
Both bounds are $K2^{o(n)}$. The internal exponent is below $0.371$.
For the last join use $1+\rho=2P_f^2/X^2$. Its time exponent is
\begin{equation}\label{sieve}
          J(c)=\log_2\gamma-\tfrac12\log_2(1-2^{2c-2}).
\end{equation}
The expected raw pair count is $2^{O(n)}$. Thus a union bound couples
the filter searches to the unrestricted trees and complete joins.

Internally we can store all visits and remove duplicate occurrence pairs
before testing coins. At the final join $J(c)$ may exceed the space budget.
Enumerate each point's product of hit lists in lexicographic order and merge
these iterators with a heap, storing one bucket at a time. This uses
$2^{bn+o(n)}$ internal records in expectation, apart from the output
dictionary. Process every pair visit and deduplicate only the verified
outputs. Even duplicate visits are covered by the work estimate. A uniform
root shift gives mean output size $2^{cn+o(n)}$, and the dictionary never
exceeds the actual number of shell points. The cutoffs below make these
bounds worst-case resource limits.

\section{Schedules, success probability and cost}\label{sec:assembly}
Start at $m_0=0.395600$. For each row of Table~\ref{tab:schedules}
use the printed $z_i$ as exact decimals and compute
$m_i=T+\log_2(\e z_i)-m_{i-1}$ without intermediate rounding.
Each single-level choice starts again at $m_0$.

\begin{table}[htbp]
\caption{Explicit choices for Theorem~\ref{thm}. The last two columns are rounded.}\label{tab:schedules}
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$T$ & $\sigma$ & $i$ & $z_i$ & $d(z_i)$ & $m_i$ \\
\midrule
0.40641&0.395592 & 1 & 0.4803262 & 0.395591010 & 0.395591450\\
&& 2 & 0.4803159 & 0.395568667 & 0.395569063\\
&& 3 & 0.4802891 & 0.395510539 & 0.395510951\\
&& 4 & 0.4802196 & 0.395359853 & 0.395360283\\
&& 5 & 0.4800399 & 0.394970598 & 0.394970988\\
&& 6 & 0.4795797 & 0.393976109 & 0.393976551\\
&& 7 & 0.4784282 & 0.391502385 & 0.391502824\\
\midrule
0.40730&0.393400 & 1 & 0.4792742 & 0.393317788 & 0.393318226\\
0.40849&0.390410 & 1 & 0.4779104 & 0.390396707 & 0.390397109\\
\bottomrule
\end{tabular}
\end{table}

Every gap $m_i-d(z_i)$ exceeds $3.8\cdot10^{-7}$, and $m_i$ is below
$\sigma$ by at least $5\cdot10^{-7}$. In the order of the three schedules
the last sieve has time exponent $J(c)$ below $0.405853$, $0.407227$
and $0.405020$, respectively. These small margins concern asymptotic
bounds. They give no estimate of practical crossover dimensions.

\subsection{Algorithm}
For each length guess prepare $M$ as in Section 5. Call the procedure at
$(1,M,0,R)$. Let $k$ be the number of rows of the chosen schedule.
\begin{enumerate}
\item On input $(i,M,t,R)$ with $i=k+1$, return the verified list from
Sections 6 and 7.
\item Otherwise prepare a short dual basis. For each of a fixed number
of independent trials choose fresh $a,u$ as in Section~\ref{sec:hash}.
Compute $D,U$ using $z_i$. Call the procedure once at $(i+1,D,u,U)$.
\item Use that single child list for the scalar and all derivative sums
in \eqn{hash}. Process successive blocks as in Section~\ref{sec:blocks}.
Verify each decoded point in $(t+M)\cap\AAa_R$ and retain distinct points
in an ordered dictionary. At the initial call keep only the best nonzero
point of $L$, testing membership immediately.
\end{enumerate}
Return the shortest verified nonzero candidate over all guesses.

\subsection{Probability accounting}
Take $\delta=\kappa=5\cdot10^{-8}$ in \eqn{energy}. Ignoring a separate
basis failure event, Lemma~\ref{recovery} gives per-target failure at most
$2^{-2\cdot10^{-7}n+o(n)}$ with ideal children. For example, three million
independent trials suffice to union bound over $2^{0.41n}$ targets.
This deliberately crude constant illustrates the cost of the proof.
At the initial call only one fixed target has to succeed, so a single
Fourier trial suffices there. In particular both single-level schedules
use just one terminal list per correct length guess. The terminal sieve
still repeats its own sampling and filtering steps.

Fix a correct guess. Expose a full tree of Fourier calls, independently of
decoding outcomes. Its size is a constant in $n$ for each fixed schedule.
Along each path the control estimate grows by at most a factor three in
expectation per edge. A polynomial threshold and a union bound give
simultaneous control with probability $1-o(1)$. Likewise use
Lemma~\ref{variance} at each last hash. Conditional on the lattices along a
path each noninitial shift is uniform modulo its own lattice. Apply
\eqn{shift} marginally at every such call. Its mean list size is
$2^{m_i n+o(n)}$ by tiling, so all noninitial lists have size at most
$p_1$ with probability $1-o(1)$.

Analyze each decoder with ideal child lists. Its own random choices are
fresh given its input. Bound the probability that a call with a good input
fails in this ideal experiment. A union bound over the predetermined tree
and induction from the terminal lists prove correctness. No child is
conditioned on successful decoding at its parent.

\subsection{Work and space}
Use global time and space cutoffs per guess, and abort a guess if a
noninitial dictionary exceeds $p_1$ distinct entries. Conditional on good
lattice choices Section 7 bounds the expected work and internal storage of
the terminal sieves over the random shifts and internal randomness. Both
exponents are strictly below the respective budgets, including the terminal
output sizes. Markov's inequality bounds the loss. At higher calls we
store only verified lists and one output block per active transform.
The input to each block is reused, so Section~\ref{sec:blocks} gives total
time $2^{Tn+o(n)}\poly(B)$ and space $2^{\sigma n+o(n)}\poly(B)$.
Apply the same cutoffs to wrong guesses. Success tends to one, and one may
use a standard exact algorithm in a fixed finite set of small dimensions.

\subsection{Bit complexity and continuous randomness}
Here are implementation details for rational input. Rescale by the length guess. Work in lattice coordinates with a rational Gram matrix, passing to Euclidean coordinates by a triangular square root when needed. Prime sampling in a factor-two window takes expected polynomial time by standard prime density and primality testing, and can be capped with negligible loss. If a wrong guess produces an invalid window, skip that guess. Choose the grid sufficiently fine that a correct guess puts $\lambda$ strictly inside the initial shell with relative distance $\Omega(n^{-2})$ from its boundaries.

Use reduced representatives of shifts, retaining the removed lattice
coordinates. All bases, group labels and changes of basis have polynomial
bit lengths. For example after LLL the basis lengths in determinant units
are $2^{O(n)}$ on controlled instances by transference. The dual basis
used to round is reduced further as in Lemma~\ref{recovery}. The two
prime residues and labels in \eqn{hash} use exact integer arithmetic.
Prime-length FFTs can be implemented by chirp convolution and padding to a
power of two.

One may couple the continuous construction to dyadic random inputs of polynomial precision. Choose the integer indices of listed points as the discrete data to be preserved. In a uniform translate the expected number of points within relative width $\eta$ of either boundary of a requested shell is at most $2^{O(n)}\eta$ for $\eta\ll1/n$, by tiling. The same estimate with a $2^{O(n)}$ factor applies to the internal norm and midpoint tests, by integrating the two independent intensity bounds in Section 7. For a difference or midpoint, fix one point and integrate a boundary layer for the other. The deterministic label conditions require no numerical comparison. Root tests on the input lattice use exact rational squared norms.

The subexponential chain has polynomial depth and bases of polynomial bit length. Nearest-plane boundaries inside the bounded leaf regions lie on at most $2^{\poly(n+B)}$ hyperplane pieces with coefficients of polynomial bit length, where $B$ denotes input bit length. This follows by bounding the successive integer rounding coefficients using the basis and its Gram--Schmidt lengths. Their boundary layers have probability at most $2^{\poly(n+B)}\eta$ under the uniform leaf proposals. One can draw uniform directions and rotations by normalizing Gaussian vectors and orthogonalizing Gaussian columns, and radii by inverse volume. With negligible loss all intermediate nonzero projection lengths exceed $2^{-\poly(n+B)}$ and the Gaussian inputs are polynomially bounded, by the one-dimensional Gaussian density bound and Gaussian tails. The cap tests may include an extra vanishing tolerance, using the original threshold for coverage and the relaxed threshold for work. Uniform coins can be coupled to the stated probabilities with the same precision.

Choose $\eta=2^{-P(n+B)}$ with a sufficiently large polynomial $P$, and then enough guard bits to make all perturbations smaller than $\eta$. The estimates above and a union bound over the capped computation give $o(1)$ probability of changing a required discrete decision. A change of fundamental-domain representative is undone by adding back its exact lattice index. Conditional on the same child indices, each component on the left side of \eqn{hash} is a sum of at most $2^{O(n)}$ terms, with factors of size and Lipschitz constants at most $2^{\poly(n+B)}$. Ordinary polynomial-precision evaluation, including the FFT, gives absolute error $2^{-\Omega(n^2)}$ if desired. The taper and its derivatives have polynomially bounded bit complexity away from their piecewise boundaries. The scalar in a good bucket is at least $2^{-O(n)}$ in magnitude and the final rounding margin tends to $1/2$. Other buckets may decode arbitrarily and are verified. This proves the finite-precision version of the stated bound.

\section{The limiting exponent}\label{sec:limit}
For a shell exponent $m$, let $z_m$ be the unique root of $d(z_m)=m$ in $(0,1/2)$ and set
\[
  F(m)=2m-\log_2(\e z_m),\qquad
  T_*=F(\beta),\qquad \beta=\tfrac12\log_2(2\e/\pi).
\]
The cost of keeping the exponent unchanged, at equality in the signal bound, is $F(m)$. Writing $s=\sqrt{1-4z_m^2}$ gives
\[
 d(z_m)-\log_2(\e z_m)=\frac{\operatorname{atanh}(s)-s}{\ln 2},
 \qquad F'(m)=2-\frac1{1-s}.
\]
Thus $F$ has no interior maximum on $[0.39,\beta]$ and $F(0.39)<0.404$.
The maximum is $F(\beta)$, with $z_\beta=0.480330093286\ldots$.

For $T>T_*$ sufficiently close to $T_*$ choose $m_0>\beta$ close enough
that $F(m)<T$ on $[0.39,m_0]$. For proposed child exponent $v$ at input $m$
the necessary choice is $z=2^{v+m-T}/\e$. At $v=m$ this is strictly less
than $z_m$, so $d(z)<v$ holds with uniform slack by compactness, first
on $[0.39,\beta]$ and then in a small fixed neighbourhood. Decrease $v$
from $m$ by a sufficiently small fixed step. Take $m_0-\beta$ smaller than
this step, so the first child already fits strictly below $\sigma=\beta$.
Shorten the final step to land at $0.39$. The last join costs
$J(0.39)<0.405$. Choosing $\delta,\kappa$ and the constant number of
trials according to the new slack proves the limiting claim of
Theorem~\ref{thm}. No schedule attaining equality at $T_*$ is required.

\subsection{Why a different weight alone does not remove the loss}
The next estimate describes a restriction on the proof method. Let
$\Omega,E\subseteq\R^n$ be measurable sets of finite positive volume, with
$|\Omega||E|=(\e z)^n2^{o(n)}$ for fixed $0<z<1/2$. For any nonzero $g\in L^2$ supported
on $\Omega$, the sharp Hausdorff--Young inequality \cite{beckner} and
Hölder's inequality give, for $1<r<2$ and $r'=r/(r-1)$,
\[
 \frac{\|\mathbf1_E\widehat g\|_2^2}{\|g\|_2^2}
 \le (|\Omega||E|)^{2/r-1}
       \left(\frac{r^{1/r}}{(r')^{1/r'}}\right)^n .
\]
Substitute $2/r-1=s(z)$ and simplify. The right side becomes
$\exp(n(s(z)-\operatorname{atanh}s(z))+o(n))$. In particular
\begin{equation}\label{hy}
 \frac1{|E|}\int_E|\widehat g|^2
       \le |\Omega|\|g\|_2^2\,2^{-d(z)n+o(n)} .
\end{equation}
This applies to arbitrary shapes and complex weights. On the thin shell
the normalized taper attains this exponential ratio. With a uniform target
shift, $|E|/\det M=2^{mn+o(n)}$, $|\Omega|/\det D=2^{m'n+o(n)}$.
Charging $\|g\|_2^2/(p\det M)$ as noise while requiring comparable
signal on a fixed fraction of target volume forces $m'\ge d(z)$.
For $m'\le m$ this requires $T\ge F(m)$ by \eqn{penalty}. For $z\ge1/2$
the same conclusion in the range of interest follows from Plancherel,
which forces $T\ge m$ and hence rules out descent. Indeed
$T=m+m'-\log_2(\e z)\ge m$ would imply
$m'\ge\log_2(\e/2)>m$.

\paragraph{Exact radii.}
Fix $z$ by $|\Omega|V(R)=(\e z)^n 2^{o(n)}$, with $0<z<1/2$.
For a target of fixed length $R$ in a uniformly random direction the
same average bound holds when $\Omega$ lies in a translate of a ball
of radius $2^{o(n)}/R$. Translate the support to the origin, which
changes only a phase. For a unit direction $\omega$, put
$G_\omega(t)=\widehat g((R+t)\omega)$ and choose $B_0$ with
$B_0R=2^{o(n)}$, $B_0 R\ge n^5$, so its univariate frequencies lie
in $[-B_0/2,B_0/2]$. With $\operatorname{sinc}(x)=\sin(\pi x)/(\pi x)$,
\[
 \psi(t)=2B_0\operatorname{sinc}(2B_0t)
                  \operatorname{sinc}(B_0t/(2n))^{2n}
\]
has Fourier transform one on this interval by convolution of normalized
boxes. Thus $G_\omega(0)=\int\psi(t)G_\omega(t)\,dt$.
The $L^1$ norm of $\psi$ is polynomial in $n$ and its tail beyond
$R/n^2$ has mass $2^{-\Omega(n\log n)}$, by the elementary sinc bound.
Cauchy--Schwarz, $|\psi|\le2B_0$ and $|G_\omega|\le|\Omega|^{1/2}\|g\|_2$
bound the spherical mean square by $2^{o(n)}$ times the average over the
annulus $R\pm R/n^2$, plus $2^{-\Omega(n\log n)}|\Omega|\|g\|_2^2$.
Apply \eqn{hy} on that annulus. This restriction concerns the full-energy
noise budget and a weight chosen independently of the unknown direction.
It gives no general lower bound for SVP.

\paragraph{Unbounded frequency support.}
The diameter condition can be dropped. Write $M_\Omega$ for the
operator norm of $g\mapsto\widehat g(R\,\cdot)$ from $L^2(\Omega)$ to
$L^2$ of the uniform probability measure on the sphere of directions.
It is at most $|\Omega|^{1/2}$. For a unit input $g$, translate a grid
of cubes of side $n^6/R$ so that the part of $g$ within $n^3/R$ of
a wall has norm at most $\sqrt{2}/n$. Such a translation exists by
averaging. Each remaining piece satisfies the preceding estimate
with the same global $|\Omega|$, so the sum of squared output norms is
at most $|\Omega|2^{-d(z)n+o(n)}$. Between distinct pieces the kernel
in the squared output norm is
$F_{n-2}(2\pi R\norm{y-y'})$, of absolute value
$2^{-\Omega(n\log n)}$ by the Bessel bound of Lemma~\ref{kernel}
and the gap $2n^3/R$. The total cross contribution is thus bounded
by $2^{-\Omega(n\log n)}\|g\|_1^2$. Restoring the discarded part
and taking the supremum gives
\[
 (1-\sqrt{2}/n)M_\Omega
 \le |\Omega|^{1/2}2^{-d(z)n/2+o(n)}.
\]

\section{One chain of Fourier lists}\label{sec:chain}
The preceding proof lets one bucket fail on one point, then amplifies
by rebuilding the entire child list. Here we pay for more measurements of
the \emph{same} list. The argument needs a uniform estimate on the
contribution of distant points. Independence of the errors in different
buckets is unnecessary.

\begin{theorem}[One chain]\label{chain}
For each of the explicit schedules of Table~\ref{tab:schedules}, one can
use a single hash and one child shift per Fourier level, with the same
time and space bounds and success probability $1-o(1)$ for a correct
length guess. In particular the seven-level construction needs only
one invocation of the complete terminal listing algorithm.
\end{theorem}
The number of transforms per level is polynomial. The terminal listing
still uses the repetitions in Section 7. The result changes the recursion
tree, with no change in the leading time exponent. The constants in the
proof are large.

\subsection{A uniform bound for a random linear hash}

\begin{lemma}[Simultaneous control of all hash buckets]\label{allbins}
Use lattice coordinates and let $p=p_1p_2=2^{Tn+o(n)}$, where both
distinct primes have positive fixed exponents. Choose $h$ as in
\eqn{transition} and $u$ independently uniform on $\mathbb T^n=(\R/\Z)^n$.
Suppose $w:\Z^n\to\mathbb C$ is fixed, supported in $[-D,D]^n$
with $D=2^{o(n)}$, and for some $S>0$ and fixed $\gamma>0$ satisfies
\[
  \|w\|_\infty\le S2^{-\gamma n+o(n)},\qquad
  \|w\|_2^2\le p S^2 2^{-3\gamma n+o(n)} .
\]
Then, except with probability $2^{-\Omega(n)}$,
\[
  \max_{b\bmod p}\left|\sum_{h(d)=b}w(d)\ex(\ip{d}{u})\right|
                   \le S2^{-\gamma n/2}.
\]
\end{lemma}

\begin{proof}
Divide by $S$ and put $\varepsilon=2^{-\gamma n}$. All torus integrals
use probability measure. Write $W(v)=\sum_d w(d)\ex(\ip{d}{v})$.
We first arrange $\|W\|_\infty\le p\varepsilon 2^{o(n)}$ for the proof.
Clip $W$ radially to magnitude $p\varepsilon$, producing $W_0$. Then
$\|W-W_0\|_1\le\|W\|_2^2/(p\varepsilon)\le\varepsilon^2 2^{o(n)}$.

To keep finite frequency support, take $D$ a positive integer and
let $F_N$ be the Fej\'er kernel with coefficients $(1-|j|/N)_+$.
The product kernel $V$ with one-dimensional factors
$(n^2F_{n^2D}-F_D)/(n^2-1)$ has multipliers in $[0,1]$,
equal to one on the support box and zero outside $[-n^2D,n^2D]^n$.
Its $L^1$ norm is at most $((n^2+1)/(n^2-1))^n=O(1)$.
Thus $\widetilde W=V*W_0$ satisfies the desired supremum bound,
$\|\widetilde W\|_2\le\|W\|_2$ and
$\|W-\widetilde W\|_1\le\varepsilon^2 2^{o(n)}$ since $V*W=W$.
The new coefficients still satisfy the two hypotheses. Moreover, writing
$h(d)=\ip{a}{d}\bmod p$, the maximum change in any bucket is bounded by
\[
       \frac1p\sum_{j=0}^{p-1}|W-\widetilde W|(u+ja/p).
\]
Its expectation is at most $\varepsilon^2 2^{o(n)}$. By Markov the
change is at most $\sqrt{\varepsilon}/2$ except with exponentially small
probability. We henceforth use $w,W$ for the modified pair.

\paragraph{The moment expansion.}
Fix an even integer $m$ with $m\gamma/2>T$. Expand the $m$-th absolute
powers of the buckets and sum over all buckets. Integrating over $u$
keeps tuples $d_1,\ldots,d_m$ for which the sums of the two halves agree.
Their weights are $\prod_i w_i(d_i)$, with $w_i=w$ in the first half
and $w_i=\overline w$ in the second. Let $L\subseteq\mathbb Q^m$ be
the row space of the matrix with these vectors as columns, and write
$r=\dim L$. Agreement of the sums depends only on $L$ and passes to
subspaces. The differences $d_i-d_1$ have rank
$r-\mathbf1_{(1,\ldots,1)\in L}$, since subtracting the first coordinate
from every coordinate has kernel spanned by the all-ones vector.
This rank is unchanged modulo either prime, as all nonzero minors
have magnitude $2^{o(n)}$ for fixed $m$. Thus the probability of a common
hash is constant for each $L$ and at most $p^{1-r}$, by counting nonzero
linear forms.

There are only $2^{o(n)}$ possible row spaces, as at most $m$ rows in
the enlarged box specify one. For each such space the sum with row
space \emph{equal} to it can be expressed using sums with row space
\emph{contained} in subspaces. Indeed subtract the exact sums for all
proper attainable subspaces and iterate. Strict chains have length at
most $m+1$, so there are only $2^{o(n)}$ terms in total. The factor
$p^{1-r}$ can only increase when passing to a subspace. It therefore
suffices to prove, for each rank-$r$ space $L$,
\begin{equation}\label{rowspacebound}
 \left|\sum_{\operatorname{row}(d_1,\ldots,d_m)\subseteq L}
                 \prod_{i=1}^m w_i(d_i)\right|
                  \le p^r\varepsilon^m 2^{o(n)} .
\end{equation}

\paragraph{A basis averaging fact.}
For a family of linear forms indexed by $J$ with rank function $\rho$
and total rank $s$, suppose
$|J\setminus I|\ge2(s-\rho(I))$ for every $I\subseteq J$.
There is a probability distribution on bases in which every index
has marginal at most $1/2$. Otherwise separating the convex hull of
the basis indicators from $\{x:x_i\le1/2\}$ gives nonnegative costs
$c_i$ such that every basis costs more than $\sum_i c_i/2$. But the
greedy basis in increasing cost order has cost
\[
   \int_0^\infty (s-\rho(\{i:c_i\le t\}))\,dt\le\frac12\sum_i c_i .
\]
Consequently a product of functions bounded by $A$, one per index,
can be integrated in absolute value at cost at most
$A^{|J|-2s}B^{2s}$ if on each basis the integral of the product of
squared magnitudes is at most $B^{2s}$. Indeed take the geometric mean
of those squared products using the basis probabilities, bound the
remaining powers by $A$, and apply H\"older. This also applies to sums.

\paragraph{Proof of \eqn{rowspacebound}.}
Let $\rho$ now denote the rank of the coordinate forms on $L$.
Choose $J\subseteq\{1,\ldots,m\}$ maximizing $|J|-2\rho(J)$, and
put $s=\rho(J)$, $K=\{1,\ldots,m\}\setminus J$. Comparison with
subsets of $J$ gives the basis averaging condition on $J$.
Comparison with supersets gives $|I|\le2\rho'(I)$ for $I\subseteq K$,
where $\rho'(I)=\rho(J\cup I)-s$ is the coordinate rank on the space
$L_0$ of vectors in $L$ vanishing on $J$, viewed inside $\mathbb Q^K$.

Fix an extendible tuple on $J$. The remaining columns satisfy precisely
a system $\sum_{i\in K} A_{ji} d_i=v_j$ with $v_j\in\Z^n$, where
the rows of the integer matrix $A$ form a rational basis of $L_0^\perp$.
Write $a=|K|-(r-s)$ for their number. The column rank on $I\subseteq K$
equals $|I|-(r-s)+\rho'(K\setminus I)$, by restriction of the kernel.
Hence the columns satisfy the basis averaging condition of rank $a$.
Express the constraints by integration over $a$ torus variables
$\theta_j\in\mathbb T^n$. Up to a phase the integrand is a product of
the Fourier polynomials of $w_i$ at $\sum_j A_{ji}\theta_j$.
For any basis the corresponding arguments are independent uniform
torus points, since a nonsingular integer matrix preserves Haar measure.
The absolute value of this conditional sum is therefore bounded by
$\|W\|_\infty^{|K|-2a}\|w\|_2^{2a}$ by basis averaging and Parseval.

Finally sum over the extendible columns on $J$ in absolute value.
They are determined by any basis on $J$, so their projection to those
basis coordinates is injective. Basis averaging bounds this factor by
$\|w\|_\infty^{|J|-2s}\|w\|_2^{2s}$. Empty factors are one. Multiplying
and using $\|w\|_2^2\le p\varepsilon^2 2^{o(n)}$ proves
\eqn{rowspacebound}, since $|K|-a+s=r$.

The expected sum of the $m$-th powers is thus at most
$p\varepsilon^m 2^{o(n)}$. Markov's inequality at
$(\sqrt{\varepsilon}/2)^m$ and the earlier clipping estimate prove the
claim.
\qed\end{proof}

\subsection{Polynomial measurements on the same shell}\label{sec:poly}
Normalize $X=x/R$ on the primal side. In this section replace the taper
in Section 2 by
\[
  W_*(r)=\left(\frac{4(r^2-\alpha^2)(1-r^2)}
                            {(1-\alpha^2)^2}\right)^{3n}
                         \mathbf1_{[\alpha,1]}(r),\qquad \alpha=1-n^{-2}.
\]
Write $Z_*=n\int_\alpha^1 W_*(r)r^{n-1}\,dr$,
$f_*(y)=W_*(\norm{y}/U)/(V(U)Z_*)$ and $K_*=\widehat f_*$.
We have $0\le W_*\le1$ and $Z_*^{-1}=n^{O(1)}$, by restricting the
integral to an interval of width $(1-\alpha^2)/n$ about the maximum
in the variable $r^2$. The new $K_*$ has the same positive signal as in
Lemma~\ref{taper}. A polynomial $Q(X)$ of degree
$D=O(\log^3 n)$ can be measured by the weight
\[
             Q\big(\nabla_y/(2\pi i_{\rm c}R)\big) f_*(y).
\]
All boundary terms vanish. Its Fourier transform is $Q(x/R)K_*(x)$.
We use polynomials with sum of absolute coefficients at most $n^{O(D+1)}$.
The corresponding weight is bounded by $2^{o(n)}/V(U)$, since each
derivative of order $j\le D$ of the scaled bump costs at most
$n^{O(j+1)}U^{-j}$ by the product rule and $RU=\Theta(n)$.

\begin{lemma}\label{far}
Suppose $0.46\le z\le0.481$, $0.3775\le m\le0.39561$, and
$c=\tau+\log_2(\e z)-m>d(z)+3.8\cdot10^{-7}$, with $\tau$ the
total modulus exponent. At a controlled shifted call with uniform $t$,
or at the prepared initial call of Section 5 with $t=0$, consider any
polynomial number of the above measurements chosen independently of
the current hash and shifts. Set $S_0=2^{-d(z)n/2}$.
For any fixed $0.0015\le\Delta\le0.003$, with probability $1-o(1)$
the terms with $\norm{x}>2^\Delta R$ in every bucket of every
measurement have total complex amplitude in absolute value at most
$S_0\,2^{-4\cdot10^{-8} n}$.
\end{lemma}

\begin{proof}
We record the tail details since a large polynomial multiplier can affect
the convergence of the Fourier series. Uniformly for $w=z\norm{x}/R$
in a compact subinterval of $(0,1/2)$, positive spherical averaging
gives $|K_*(x)|^2=2^{-d(w)n+o(n)}$. For $w\ge0.499$ we have
\begin{equation}\label{polybound}
 |Q(x/R)K_*(x)|^2
       \le 2^{o(n)}(\e w)^{-n}\min(1,w^{-2}).
\end{equation}
Indeed, start from the radial average of $F_{n-2}(nwr)$ in Lemma~\ref{kernel}.
Use $(r^jF_j(ar))'=jr^{j-1}F_{j-2}(ar)$ to integrate by parts
$D+2$ times. At each step the weight is differentiated and divided
by $r$, up to constants, and the index of $F$ increases by two.
The total factor is $n^{O(D+1)}$ by the product rule on $[\alpha,1]$.
For the resulting $F_{n+2D+2}$, Stirling and $|J_\nu|\le2$ give the
squared bound $2^{o(n)}(\e w)^{-n}w^{-2D-2}$, absorbing $Q$ as claimed.

The squared $\ell_2$ norm of the coefficients, including the near part,
has expectation at most $2^{(\tau-c)n+o(n)}$. For a uniform shift this
follows by tiling and Plancherel as in \eqn{shift}. At the initial call
use the count of Section 5, \eqn{polybound} and
$d(w)\ge\log_2(\e w)$ on $[1/\e,0.499]$. For $w<1/\e$ use $|K_*|\le1$.
Here $\tau-c=m-\log_2(\e z)>0$ at the initial call in all uses below.
Consequently we may allow $5\cdot10^{-8}$ slack in this exponent for
all measurements simultaneously. On the far part the individual
coefficients are bounded by $S_0 2^{-0.0003n}$ for large $n$. Indeed
$d$ has derivative $1-s(w)>0.60$ in $\log_2 w$ for $w\ge0.46$ below
the transition, and $\log_2(0.499\e)>d(0.481)+0.01$.

We may truncate at $\norm{x}/R=2^{\sqrt n}$. Integrate by parts
$2n$ times in the direction $x/\norm{x}$ in the defining Fourier
integral for $K_*$. The product rule gives
$|K_*(x)|\le n^{O(n)}(\norm{x}/R)^{-2n}$.
Packing in dyadic annuli, using control, bounds the discarded absolute
sum by $2^{-\Omega(n^{3/2})}$ even after multiplication by $Q$.
In lattice coordinates the remaining support fits in a box of radius
$2^{o(n)}$ by the short dual basis of Lemma~\ref{recovery}, reducing
$t$ in its primal fundamental domain. The basis change preserves the
uniform laws of both forms. Apply Lemma~\ref{allbins} to the far part
with $S=S_0$ and $\gamma=10^{-7}$.
The squared-norm margin is greater than
$3.8\cdot10^{-7}-5\cdot10^{-8}>3\gamma$.
The proof of that lemma gives exponentially small failure for fixed
$\gamma$, so polynomially many measurements are allowed.
\qed\end{proof}

\subsection{Separating the remaining points}
We now prove Theorem~\ref{chain}. The initial call can keep the simple
decoder in Section 3, since only one prescribed point has to be found.
For every other Fourier call take $\Delta=0.003$ and call a point
near when $\norm{x}\le2^\Delta R$. Tiling and Markov bound their total
number by $2^{(m+\Delta+10^{-7})n}$ with high probability. Two further
events hold with high probability.
\begin{enumerate}
\item Every two near points in the same bucket have distance at least
$\gh_M$. Indeed, by \eqn{thetap} the count of nonzero points of $M$
within $\gh_M$ is at most $2^{n/(2\e\ln2)+o(n)}$. None is a nonzero
prime multiple by control, and each belongs to the kernel with probability
at most $1/p$.
\item Each bucket's near points span an affine space of dimension below
$60$. For any affinely independent $61$ of them, the $60$ differences
from the first remain independent modulo each prime. Their integer
coordinates in the reduced basis are $2^{o(n)}$, so any fixed nonzero
minor is smaller in magnitude than either prime. The probability of a
common hash is at most $p^{-60}$. A union bound works since
$61(0.395600+0.003+10^{-7})<60\cdot0.40641$.
\end{enumerate}
The scaled near points in one bucket have norm at most $1.01$, mutual
distances above $0.75$, linear span of dimension at most $60$, and
cardinality at most $4^{60}$ by packing, for large $n$.

Draw $n^2$ independent standard Gaussian vectors $g$. For each of them
let $h_0=\lceil(\log_2 n)^3\rceil$ and measure
\begin{equation}\label{peel}
        q_g(X)^{h_0}(1,X),\qquad
                  q_g(X)=5-\norm X^2+\ip{g}{X}.
\end{equation}
These measurements use the same list, hash and shift. With high probability
all $\norm g\le n$. They can be evaluated in polynomial time per point.
In scaled coordinates $y/U$, the operator for $q_g$ is a linear combination
of the identity, the Laplacian and a directional derivative. For
$s=\|y/U\|^2$ and $t'=\ip{g}{y/U}$ these last two operators in the scaled
variables are
\[
 4s\partial_{ss}+2n\partial_s+4t'\partial_{st'}+\|g\|^2\partial_{t't'},
       \qquad 2t'\partial_s+\|g\|^2\partial_{t'} .
\]
Thus we only manipulate bivariate polynomials of degree $O(n)$ and
take one more derivative for each coordinate channel.

Fix a near point $X$ in a bucket. With a constant probability independent
of $n$, the projection of $g$ onto the span of that bucket's near points
is within $0.05$ of $2X$. This follows by the Gaussian density in at most
$60$ dimensions. Then $q_g(X)\ge4.94$, all near values are positive,
$q_g(X)<7$, and for any other near point $Y$,
\[
 q_g(X)-q_g(Y)\ge \norm{X-Y}^2-0.05\norm{X-Y}>0.52 .
\]
A union bound over all near points shows that each has such a measurement
with probability $1-o(1)$. The directions are chosen independently of
the buckets.

Process one bucket at a time. In a pass, try the scalar-to-vector ratio
of Section 3 on each residual measurement, skipping denominators below
$2^{-n}$. Check the decoded lattice index, hash and near radius.
Subtract every newly verified near point once from all measurements of
that bucket, recording it for output only if it belongs to the requested
shell. Stop after a pass finds no new point or after $4^{60}$ passes.

If a requested point remains, a remaining near point maximizing
$|K_*(x)|$ has magnitude at least $S_0 2^{-o(n)}$. In its favourable
measurement the other near terms relative to its scalar contribution
have norm at most
$3\cdot4^{60}(1-0.52/7)^{h_0}$.
Lemma~\ref{far} makes the far part exponentially negligible as well.
Hence the coordinate error in units of $R$ is
$2^{-\Omega(\log^3 n)}$, enough for rounding against a dual basis
of relative length $2^{O(\log^2 n)}$. This holds after \emph{any}
verified removals. Each pass with a requested point left therefore
makes progress. No assumption on how the queue of decoded points
depends on the data is needed.

\paragraph{Precision and resources.}
For a verified near point, compute its contribution to \eqn{peel}
using its known phase and $K_*(x)$. Expanding the Fourier exponential
through degree $n^3$ gives error $2^{-\Omega(n^3\log n)}$ since its
argument is $O(n)$. Odd moments vanish. The spherical moment of degree
$2j$ in one coordinate is
$\prod_{i=0}^{j-1}(2i+1)/(n+2i)$, and the radial moment is an integral
of a polynomial. Polynomially many guard bits therefore suffice for
absolute error $2^{-n^2}$ after subtraction. Section 8 applies also to
the new near boundary by tiling. The Gaussian separation event has
constant slack if we use a slightly smaller ball in its proof.

Keep the measurements for one FFT block together and erase them after
processing that block. The extra polynomial factors leave the costs in
Section 8 unchanged. Expose one path of hashes and shifts. At each
noninitial level the shift is marginally uniform given the lattices.
Apply the estimates to each ideal input, then induct from the single
terminal list. A union bound over the seven levels completes the proof
of Theorem~\ref{chain}.

\section{A conditional route below 0.4 via Fourier peak locations}\label{sec:peak}

The uniform tail bound lets us remove the colour coordinate entirely.
Here the input is a single list of residues with unit weights. The
subroutine reports positions. It need not estimate any complex phase.
Write $N=p_1p_2$ with primes of exponents $0.210$ and $0.203$, so
$N=2^{0.413n+o(n)}$. For a vector $A$ of nonnegative integer counts set
\[
  \mathcal F_b(A)=\sum_{j\in\Z_N} A_j\ex(-bj/N),
  \qquad L_N=N^{0.4645}.
\]

\begin{definition}[Fourier peak reporting]\label{def:peak}
The input is given by the list of positions, repeated according to
multiplicity. It satisfies
\[
 \sum_j A_j^2\le N^{0.928},\qquad
 \#\{b:|\mathcal F_b(A)|\ge L_N/2\}\le N^{0.964}.
\]
Report a set that includes every $b$ with $|\mathcal F_b(A)|\ge L_N$
and none with $|\mathcal F_b(A)|<L_N/2$.
\end{definition}

\begin{theorem}[Conditional]\label{peakclaim}
If Definition~\ref{def:peak} can be solved in $N^{\alpha+o(1)}$ time with
bounded error on these promised inputs, randomized classical worst-case
exact SVP has time exponent at most
\[
                    \max\{0.39954,\,0.413\alpha\}.
\]
In particular $\alpha=0.967$ gives $0.39954$, and $\alpha=0.968$ gives
$0.399784$. We do not have such a reporting algorithm.
\end{theorem}

\begin{proof}
Use the initial preparation and hash with $\tau=0.413$ and $z=0.474$.
With $d=d(z)$, the parameters are
\begin{align*}
 c&=\tau+\log_2(\e z)-m_0=0.3830540051\ldots,\\
 d&=0.3821742614\ldots,\qquad J(c)=0.3995392633\ldots,\\
 c/2&<0.413\cdot0.4645=0.1918385<c-d/2.
\end{align*}
Take $\Delta=0.0015$ in Lemma~\ref{far}. Write $v$ for a fixed shortest
vector in $L$, and $b_*=h(v)$. Except with probability $o(1)$ there
are at most $2^{0.3972 n}$ near points, no other near point hashes to $b_*$,
and $b_*$ is a unit modulo $N$. The first two claims follow from the
expected count $2^{(m_0+\Delta)n+o(n)}$, Markov and the collision estimate
of Section 4. Control excludes nonzero prime multiples at these radii
and each prime divides the hash of $v$ with probability at most its
reciprocal.

\paragraph{Unit weights.}
Let $K_R=K_*(R\omega)$ for any unit vector $\omega$. For a uniform shift
$u\bmod M^*$ list the shell by Sections 6 and 7. Retain every point $y$
independently with probability
\[
   \rho W_*(\norm y/U),\qquad
   \rho=\frac{L_N}{K_R\,N\det(M)V(U)Z_*}.
\]
This is feasible since $\rho=2^{(0.1918385-c+d/2)n+o(n)}=o(1)$.
A relative approximation $1+o(1)$ to $\rho$ suffices. Let $A(u)$ count
the retained labels modulo $N$. With the list fixed, \eqn{hash} gives
\[
 \E_{\rm coins}\mathcal F_b(A(u))
      =\frac{L_N}{K_R}
          \sum_{\substack{x\in M\\ h(x)=b}}K_*(x)\ex(\ip{x}{u}).
\]
The ratio $K_*(v)/K_R=1+O(1/n)$ follows from the uniform Debye formula
on a compact interval and $\norm v/R=1+O(n^{-2})$.
By Lemma~\ref{far}, at $b_*$ the mean is consequently
$L_N(\ex(\ip{v}{u})+o(1))$. Outside the hashes of near points every
mean has magnitude $o(L_N)$. A complete list has at most $2^{0.3831 n}$
points with high probability by tiling. Hoeffding's inequality applied
to both components, then a union bound over $N$ outputs, gives error
$o(L_N)$ simultaneously since $0.3831<2\cdot0.1918385$.

\paragraph{Checking the input promise.}
For the unthinned counts $m_j$,
periodization of the indicator of the shell gives
\[
 \E_u\sum_j m_j^2
  =N\big(\det M\cdot\vol(\AAa_U)\big)^2
                    \sum_{x\in M}|K_U(x)|^2 .
\]
The last kernel here is the \emph{untapered} normalized shell transform.
By Section 5 with \eqn{tail}, taking expectation over the initial
extension bounds the right side by $2^{cn+o(n)}$.
Markov and $c<0.413\cdot0.928$ give enough slack even for the sum of
two such arrays with arbitrary cyclic offsets. Every array used below
is such a sum. Outside the same set of at most $2^{0.3972n}$ near
hashes, its spectrum has magnitude $o(L_N)$ by the preceding estimates.
Since $0.3972<0.413\cdot0.964$, both promises hold simultaneously
with high probability for polynomially many uses.

\paragraph{Reading the bits from reported sets.}
Fix a short dual basis vector $w$ of $M^*$ as in Lemma~\ref{recovery}.
The integer $a=\ip{v}{w}$ has absolute value at most
$2^{O(\log^2 n)}$. Use the same hash and compare the list at $u$ to
the list at $u+w/2^j$ for successive $j\ge1$. All these shifts are
marginally uniform. Restore the original coset labels if reducing the
shift. Write $\mathcal T_t$ for cyclic translation of an input by $t$.
At $b_*$ the combined array
$A(u)+\mathcal T_t A(u+w/2^j)$ has magnitude
\begin{equation}\label{bittest}
      L_N\left|1+\ex(a/2^j-b_*t/N)\right|+o(L_N).
\end{equation}
For each bit make queries for $O(n)$ uniform offsets $t\in\Z_N$, with
a sufficiently large constant. Maintain a candidate residue for every
$b$ seen in the union of the returned sets, treating absent reports as
zero. At a candidate $b$ with previous residue $a_0\bmod 2^{j-1}$ in
$[0,2^{j-1})$, use an offset satisfying
\[
             \|a_0/2^j-bt/N\|_{\R/\Z}\le1/32 .
\]
For $b_*$ such an offset exists with high probability since $b_*$
is a unit. At that frequency the two possible residues modulo $2^j$
give magnitudes above $1.9L_N$ and below $0.3L_N$, respectively.
Membership therefore gives the bit. In particular to seed the dictionary
one may take the union of the reports for the very first bit. Regardless
of that bit, a random offset gives magnitude above $1.9L_N$ with
constant probability. Only the true index has to survive. No scan over
$\Z_N$ is needed.

After sufficiently many bits, recover the signed inner product by centred
lifting. Do this for all dual basis vectors, solve for candidates and
verify them exactly. Boost the reporting probability by repeating calls
and taking a majority for each index. A sparse dictionary suffices even
for this operation. Enforce cutoffs on time and returned list length,
including on incorrect guesses. Sieve calls cost $2^{J(c)n+o(n)}$ on
the good event with subexponential slack. Building all inputs and reading
all outputs costs at most $2^{0.413\cdot0.964n+o(n)}$ aside from the
sieves and oracle calls. Section 8 applies to the thinning coins and
to each marginally uniform shift. This proves the claimed exponent.
\qed\end{proof}

\paragraph{Size of the remaining gap.}
A full FFT takes $N^{1+o(1)}$ time. Parseval alone would give a bound
$4N^{1+0.928-2\cdot0.4645}=4N^{0.999}$ on the number of frequencies
above the lower threshold. The stronger promise in
Definition~\ref{def:peak} comes from the lattice and the simultaneous
tail bound. An algorithm whose cost follows the Parseval bound would
miss the target. An algorithm exploiting the actual number of peaks
in the presence of the much larger total spectral energy would suffice.

\subsection{One fixed problem for every improvement over the limit}
\label{sec:fixed}
We next trade a slightly denser input and a higher output cap for a
stronger time implication. We allow a length divisible by four to encode
the phases introduced by a shifted parent. The exponents in the next
problem are fixed independently of the desired gain.

\begin{definition}[A fixed reporting problem]\label{fixed}
For length $M'=4p_1p_2$, with primes in the size ranges of Section 3,
use the same reporting rule as Definition~\ref{def:peak}, now with
\[
  \Theta=(M')^{0.487},\qquad \sum_j A_j^2\le(M')^{0.974},\qquad
  \#\{b:|\mathcal F_b(A)|\ge\Theta/2\}\le(M')^{0.974}.
\]
Thus every index of magnitude at least $\Theta$ must be returned and
every returned index must have magnitude at least $\Theta/2$. Counts
are nonnegative integers. The oracle receives a list of positions with
multiplicity. We only need lengths with
$0.4064<\log_2(p_1p_2)/n<0.4065$ and
$\log_2 p_1/n=\beta+o(1)$.
\end{definition}

\begin{theorem}[Transfer of a polynomial saving]\label{transfer}
Suppose the problem in Definition~\ref{fixed} has a bounded-error
algorithm taking $(M')^{\alpha+o(1)}$ time. For every fixed $\epsilon>0$
classical worst-case exact SVP then has a randomized algorithm with time
exponent at most
\begin{equation}\label{transferformula}
               \max\{0.974,\alpha\}\,T_*+\epsilon .
\end{equation}
In particular any fixed $\alpha<1$ would improve the limiting bound,
and $\alpha=0.98$ would give a time exponent below $0.39828$ for
sufficiently small $\epsilon$.
\end{theorem}

\begin{proof}
Choose the total hash exponent $\tau>T_*$ sufficiently close to $T_*$,
using $\sigma=\beta$ for the first prime. We use a fixed decreasing
schedule as in Section 9, starting at an $m_0\in(\beta,0.395600]$ and
ending at $0.3776$. This extension works because $F$ is increasing on
$[0.3776,0.395600]$ by its derivative and
$d(\sqrt3/4)<0.3776$. All steps have
$0.46<z<0.481$, and the terminal cost satisfies
\[
                J(0.3776)<0.395532<0.974T_* .
\]
Fix a positive $\gamma$ small enough that every gap $c-d(z)$ is greater
than $10\gamma$. Here $m$ and $c$ denote the parent and child exponents
at any one step. Use the high-order taper of Section~\ref{sec:poly}.
In Lemma~\ref{far} the fixed gap and the tail constant may be replaced
by $10\gamma$ and $\gamma/3$, respectively. Indeed allow $\gamma$
slack in the energy estimate, take $\gamma$ in Lemma~\ref{allbins},
and take a fixed $\Delta>0$ so small that
$m_0+2\Delta<0.974\tau$. Reduce $\gamma$ further so that
$\gamma<0.1\Delta$. The derivative estimate used for the far terms
then applies for this $\Delta$ as well.

\paragraph{Centred and shifted estimates.}
We need the bound simultaneously at the parent shift $t$ and at zero,
because the phase encoding also creates an unmodulated spectrum. For
uniform $t$ we have already proved the required estimates by tiling.
The initial call is covered by Section 5. We give details for a centred
noninitial call, writing $M=A^*+\Z a/p_{\rm old}$, where $A$ is the
previous controlled lattice. We claim that the near count is at most
$2^{(m+\Delta+\gamma)n}$ with high probability, and that
\begin{equation}\label{centered}
       \sum_{x\in M}|K(x)|^2\le 2^{(\tau-c+\gamma)n}
\end{equation}
holds for $K=K_*$ and for the untapered transform $K_U$.

For every nonzero coset index $j\bmod p_{\rm old}$ the random translate
$j a/p_{\rm old}+A^*$ is uniform over the primitive classes of
$A^*/dA^*$ after scaling by $1/d$, where
$d=p_{\rm old}/\gcd(j,p_{\rm old})$. All its prime factors are
exponentially large. Dropping the primitivity condition costs at most
$1+o(1)$ in an upper bound on the mean of a nonnegative function.
The grid $A^*/d$ has covering radius $2^{-\Omega(n)}\gh_M$ by control
and transference. The fine-grid argument of Section 5 thus bounds the
expected new count up to radius $rR$ by
$2^{o(n)}(2^m r)^n$ for $r\ge1/n$, with negligible mass below.
Summing in annuli as in Section 5 proves both claims for the new points,
using a fraction of the allowed slack.

For the inherited $A^*$ put $r=\norm{x}/\gh_{A^*}$. We have
$R/\gh_{A^*}=2^{m-\tau+o(1)}<1$. Thus \eqn{thetap} gives a near
count of exponent below $0.28$. For the energy, $w=z\norm{x}/R=b r$
with $b=z\,2^{\tau-m+o(1)}>0.46$. When $br\le0.499$, the bound
$|K(x)|^2\le\poly(n)\exp(-n b^2r^2)$ dominates the first line of
\eqn{thetap}, since $b^2>1/(2\e)$. For the taper this estimate follows
by averaging $F_{n-2}$ and applying the differential inequality in
Lemma~\ref{kernel} in dimension $n-2$. When $0.499/b\le r\le\sqrt{\e}$
the natural logarithm per dimension is bounded above by
$r^2/(2\e)-\ln(\e br)+o(1)$, a decreasing function with negative
initial value. Beyond $\sqrt{\e}$ the count and tail bounds cancel the
powers of $r$, leaving $(\e b)^{-n}2^{o(n)}$ after summation.
This gives a subexponential inherited energy. Since $\tau>c$, Markov
proves \eqn{centered}. These marginal bounds are sufficient along any
fixed path.

\paragraph{Four positions per label.}
Let $p=p_1p_2$. For the desired phase angle $\varphi$, a point $y$ of
label $l$ in the shifted dual list is accepted with probability
$W_*(\norm y/U)$. On acceptance allocate it to position $l+jp$ with
$j\in\{0,1,2,3\}$. With
\[
  s_y=\ex\big(\varphi-\ip{t}{y}+l/(4p)\big),
\]
the four probabilities in order are
$(1+\Re s_y,\,1-\Im s_y,\,1-\Re s_y,\,1+\Im s_y)/4$.
Use independent coins for different points. The expected factor at
index $4b+1$, including the phase from $l$, is
$\ex(\varphi-\ip{t}{y}-bl/p)/2$ on acceptance. At $4b+3$ we obtain
the conjugate mirror of this spectrum. At $4b+2$ the expectation is
zero. At $4b$ we obtain the unmodulated transform with $t=0$.

For each accepted occurrence target the multiplicity
\[
         \frac{2\Theta}{K_R\,p\det(M)V(U) Z_*}.
\]
Here $K_R=K_*(R\omega)$ as before. The exponent before rounding is
$\omega_0=0.487\tau-c+d(z)/2$. It might be negative when the schedule
has a large signal margin. To handle this case uniformly, if the displayed
quantity is below $n$, replace the multiplicity by $n$ and multiply the
acceptance probability by the displayed quantity divided by $n$.
Otherwise take the nearest integer, at a relative cost $o(1)$. In both cases the
actual multiplicity has exponent $\max(0,\omega_0)$.

At a requested point $x=t+\ell$, its term in the expected spectrum at
$4h(\ell)+1$ is now
$\Theta(1+o(1))\ex(\varphi+\ip{\ell}{u})$.
The random rounding errors for all indices are $o(\Theta)$ with high
probability by Hoeffding, since
\begin{equation}\label{slack4}
 c+2\max(0,\omega_0)
       =\max\{c,\,0.974\tau-(c-d(z))\}<0.974\tau .
\end{equation}
Here the unthinned list size is $2^{cn+o(n)}$ or less with high
probability. The same strict exponent inequality proves the input size promise, using
the unthinned squared counts from \eqn{centered} and periodization as
in Theorem~\ref{peakclaim}. Subexponential factors and $\gamma$ slack
fit inside \eqn{slack4}, decreasing $\gamma$ if necessary.

Outside the near hashes, the uniform tail estimate bounds all expected
coefficients of the modulated and unmodulated arrays by $o(\Theta)$.
The constant factor two on the unmodulated part is harmless. Hence the
number of indices above $\Theta/2$ is at most a constant times
$2^{(m+\Delta+\gamma)n}$ with high probability. Both promises still
hold on adding any two encoded lists used for the bit test.

\paragraph{Complete intermediate lists.}
Use the repetition argument of Section 8 for this reduction.
Reduce $t$ so that its inner products with the chosen short dual basis
lie in $[0,1)$, storing the removed index for the caller. Thus the
integers $\ip{\ell}{w}$ for requested points have $O(\log^2 n)$ bits.
For a prescribed point, isolation among the near points fails with
probability at most $2^{(m+\Delta+\gamma-\tau)n+o(n)}$ on a good
input. Control excludes exceptional offsets. Use the bit procedure of
Theorem~\ref{peakclaim} with $\ell$ in place of $v$ and the chosen dual basis. Instead of cyclic translations, encode the second
list at each of the $32$ phases $\varphi=j/32$. The first list has
phase zero. At $4h(\ell)+1$, choose after the queries the phase nearest
to $-a_0/2^i$ modulo one for bit $i$. Constructive and destructive
interference give the two decisions in \eqn{bittest}. The first union
of reported sets includes every isolated requested index.
Verify all candidates, retaining only true shell points.

A fixed number of independent hashes suffices to isolate each point
somewhere, by a union bound as in Section 8. Uniform tail, list-size,
input-promise and coin estimates are needed just once per query, not
once per target. The oracle's probability of reporting a legal set can
be amplified by majority per index with time and size cutoffs. The calls at a level use polynomially many
correlated child shifts, each marginally uniform. Expose all calls
before decoding. Since the depth is fixed, their number is polynomial
and the marginal arguments with cutoffs from Section 8 apply. The
test of a single residue requires no oracle calls beyond the common
queries made for the whole list. This construction may branch and uses the repetition analysis independently of Theorem~\ref{chain}.

Reading and writing all sparse lists takes time of exponent at most
$0.974\tau$. The oracle costs exponent $\alpha\tau$ and the final
sieve is cheaper than $0.974\tau$. Letting $\tau$ approach $T_*$
from above gives \eqn{transferformula}.
\qed\end{proof}

\paragraph{An explicit nine-level instance.}
Take $\tau=0.40641$, $\sigma=\beta$ and the first seven values
of $z$ in Table~\ref{tab:schedules}. Append $0.476$ and $0.4715$.
The two additional child exponents are $0.3866356956\ldots$ and
$0.3777990212\ldots$. Both new signal margins exceed $0.00028$,
and the terminal cost is below $0.395677$. Thus $\alpha=0.98$
would already give $0.3982818$ at this fixed depth.

\paragraph{Why the promise matters.}
For the fixed problem, Parseval and the input norm bound alone permit
a linear number of large coefficients. The reduction supplies an
independent bound on their count. In exponent notation, taking
$k=(M')^{0.974}$ in a generic error estimate
$\|\mathcal F(A)\|_2/\sqrt{k}$ only yields $(M')^{1/2}$ with the
stated input cap. This exceeds the reporting threshold by a polynomial
factor. The examples concern the sufficiency of a reporting algorithm.
They give no general lower bound for such algorithms.

\subsection{An alternative guarantee in terms of the fourth norm}\label{sec:four}
The following formulation dispenses with the promise on the number of
peaks. It uses the fourth norm to reduce the effect of many small coefficients.
For a vector $B$ write $B_{-k}$ for the result of deleting its $k$
largest coordinates in magnitude, replacing them by zeros.

\begin{proposition}[Conditional]\label{fourthprop}
Suppose an explicit $s$-sparse, polynomial-precision complex input of
length $p$ admits a bounded-error algorithm returning a sparse estimate
$\widetilde B$ of its DFT $B$ with
\[
           \|\widetilde B-B\|_\infty
                 \le k^{-1/4}\|B_{-k}\|_4\,2^{o(n)}
\]
in time $(s+k)2^{o(n)}\poly(B_{\rm in})$, where $B_{\rm in}$ is the
original lattice input bit length. It suffices to assume this for
$p=2^{0.5314176530\ldots n+o(n)}$ as below, $s\le2^{0.378n}$ and
$k=\lceil 2^{0.39561n}\rceil$. Then exact SVP has a classical algorithm
of time exponent $0.39561$.
\end{proposition}
\begin{proof}
Use one level, $z=0.435$, $c=0.3776$ and
$\tau=m_0+c-\log_2(\e z)$. Take two prime factors of positive constant
exponents summing to $\tau$. The sieve cost is $J(c)<0.395532$.
Use the high-order taper, scalar and coordinate channels of
\eqn{hash}, absorbing $1/p$ in the input. The number of records is at
most $2^{0.378n}$ with high probability. The target amplitude is
$S=2^{-dn/2+o(n)}$ with $d=d(z)$. The second moment argument of
Lemma~\ref{recovery} gives exponentially small relative interference at
the fixed target, since $c>d$ and the estimates of Section~\ref{sec:poly}
hold also at this $z$ by the same Bessel and annular bounds.

It remains to bound the fourth norm of each output tail. Remove every
bucket hit by a point of norm at most $R$, including zero. This removes
at most $k$ buckets with high probability by Section 5, so it upper-bounds
the tail left by optimal deletion. Split the remaining terms at
$r_0=2^{\tau-m_0-0.001}$ in units of $R$.
For $1<r\le r_0$ the expected sum of fourth powers of individual
amplitudes is at most $2^{(m_0-2d)n+o(n)}$. Indeed $zr_0<0.478$ and
$\log_2 r-2d(zr)$ decreases since $z>\sqrt3/4$.
There are at most $2^{(\tau-0.0009)n}$ points up to $r_0$ with high
probability. As in Section~\ref{sec:chain}, a fixed number of affinely
independent points, say $1001$, cannot share a bucket with high
probability by the union bound. Packing in each affine span using
$\lambda_1(M)\ge R/n^{O(1)}$ leaves at most $n^{O(1)}$ such points per
bucket. H\"older and Markov therefore give the same fourth-power bound
up to a subexponential factor after hashing.

For $r>r_0$, the individual squared amplitudes are bounded by
$2^{-(c+0.01)n+o(n)}$, since $d(zr_0)>c+0.01$ and \eqn{polybound}
handles the tail. Their squared sum is at most
$2^{(\tau-c)n+o(n)}$ with high probability by Section 5. Use
Lemma~\ref{allbins} after the same truncation, now with
$S_0=2^{(-c/2+10^{-5})n}$ and $\gamma=5\cdot10^{-6}$.
The far contribution to every bucket is at most $S_0$. Combining,
\[
       \|B_{-k}\|_4^4
       \le 2^{(m_0-2d)n+o(n)}
              +2^{(\tau-2c+4\cdot10^{-5})n+o(n)} .
\]
Both exponents are strictly below $0.39561-2d$ since
$\tau-2(c-d)=0.3954894746\ldots$. The reported error is thus
exponentially smaller than $S$ in each channel. Round the inputs with
enough bits for negligible error even in the full fourth norm. Amplify
the subroutine on each channel, taking medians on the union of reported
supports, with missing coordinates read as zero. The scalar output
includes the target index, so the ratios of Section 3 and exact
verification finish the algorithm.
\qed\end{proof}
This gives a sufficient condition for explicit sparse inputs. The
approximation algorithm in Proposition~\ref{fourthprop} is open here.

\subsection{Trading the tail norm against the transform cost}\label{sec:normtrade}
Recursion weakens the sufficient norm guarantee. For example, the
third norm already suffices to improve $T_*$ at almost linear cost in
the input and output sparsities. We can also allow extra work for
the fourth norm.

\begin{proposition}[Conditional]\label{prop:normtrade}
Fix $2<q\le4$ and $0\le a<1$. Suppose the sparse transform of
Proposition~\ref{fourthprop} works over the range of lengths and
sparsities below, with guarantee and time
\[
  \|\widetilde B-B\|_\infty
     \le 2^{o(n)} k^{-1/q}\|B_{-k}\|_q,\qquad
  p^a(s+k)^{1-a}2^{o(n)}\poly(B_{\rm in}).
\]
Here $p$ is the transform length and $s$ is the input sparsity.
Choose a fixed $z\in[0.45,0.481]$ and terminal shell exponent
$g\in[0.3776,0.3934]$. Put
\[
    z_q=\sqrt{q-1}/q,\qquad l=\log_2(\e z),\qquad d=d(z),\qquad
    W=2\beta-l .
\]
Assume $z\ge z_q$, $g>d$ and $0.4064<2g-l<W<0.532$.
For any fixed $\epsilon>0$ the classical worst-case SVP time exponent
is then at most $T_{q,a}+\epsilon$, where
\begin{equation}\label{normtrade}
 T_{q,a}=\max\left\{J(g),\
      aW+(1-a)\max\{\beta,W-q(\beta-d)/2\}\right\}.
\end{equation}
\end{proposition}

\begin{table}[htbp]
\caption{Conditional tradeoffs in \eqn{normtrade}. Decimal bounds are
rounded up. The last column still allows an arbitrarily small additive
$\epsilon$. Each row assumes the indicated sparse transform.}\label{tab:normtrade}
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
Norm $q$ & Cost parameter $a$ & Radius parameter $z$ & Terminal $g$ & $T_{q,a}$ at most\\
\midrule
3    & 0 & $z_3$      & 0.3900 & 0.405319\\
3.2  & 0 & $z_{3.2}$  & 0.3776 & 0.402651\\
3.4  & 0 & $z_{3.4}$  & 0.3776 & 0.398447\\
3.51 & 0 & $z_{3.51}$ & 0.3776 & $\beta$\\
\midrule
4 & 0.10 & 0.47107    & 0.3820 & 0.399489\\
4 & 0.20 & 0.47107    & 0.3820 & 0.403378\\
4 & 0.25 & $z_3$      & 0.3900 & 0.405319\\
4 & 0.28 & $z_{2.88}$ & 0.3900 & 0.406155\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
At a step from $m$ to $c$ with $g\le c<m\le m_0$, take
$m_0>\beta$ sufficiently close to $\beta$, and set
\[
 \tau=m+c-l,\qquad H(m,c)=\max\{m,\tau-q(c-d)/2\}.
\]
The two primes may have exponents $\beta$ and $\tau-\beta$.
Here $0.4064<\tau<0.532$ and $H(m,c)<\tau$ since $c>d>l$.
Take $p=2^{\tau n+o(n)}$ and $k=\lceil 2^{(H(m,c)+\delta)n}\rceil$
for sufficiently small fixed $\delta>0$. We only need inputs with
$s\le 2^{(c+\delta)n}$, by tiling and Markov. Use the high-order taper
and its coordinate channels, with the phase for the parent shift $t$.
All the following estimates concern the ideal lists. We use Section 5
at the initial call and uniform $t$ modulo the parent lattice at later
calls. In either case the expected point count up to radius $rR$ for
$r\ge1$ is at most $2^{(m+o(1))n}r^n$.

\paragraph{The norm estimate.}
For a channel, delete the buckets of all points of norm at most $R$.
With high probability there are fewer than $k$ of them. Set
$r_0=2^{\tau-m-\xi}$ with $\xi>0$ small enough that
$r_0>1$ and $d(zr_0)>c$. Indeed at $\xi=0$ we have
$zr_0=2^c/\e<0.499$ and strict inequality by \eqn{penalty}.
On $1\le r\le r_0$ the derivative of
$\log_2 r-q d(zr)/2$ in $\log_2 r$ equals
$1-q(1-s(zr))/2\le0$, since $z\ge z_q$. Thus summing over annuli
as in Proposition~\ref{fourthprop} bounds the expected sum of the
individual $q$-th powers for $1<r\le r_0$ by
$2^{(m-qd/2)n+o(n)}$.

With high probability there are at most $2^{(\tau-\xi/2)n}$ points
up to $r_0R$. Each bucket contains at most polynomially many of them.
Indeed the affine-rank argument in Section~\ref{sec:chain} works
conditionally on this count, with any fixed rank $j$ satisfying
$(j+1)(\tau-\xi/2)<j\tau$. Differences are unchanged by translation
and packing uses the controlled minimum. H\"older and Markov now
give the same exponent for the hashed inner terms.
For $r>r_0$ the individual squared amplitudes have exponent strictly
below $-c$ by $d(zr_0)>c$ and \eqn{polybound}. The total squared
energy has exponent at most $\tau-c$ up to arbitrarily small slack,
by Section~\ref{sec:poly}. The same estimates hold throughout the
stated $z$ interval by positive averaging up to $0.499$ and the
global tail beyond. For any sufficiently small fixed $\eta>0$ apply
Lemma~\ref{allbins} after truncation with $S=2^{(-c/2+\eta)n}$,
$\gamma=\eta/3$ and energy slack $\eta/2$. This bounds the far
contribution uniformly by $S$ with high probability. Consequently
\[
   \|B_{-k}\|_q^q
       \le 2^{(\max\{m-qd/2,\,\tau-qc/2+q\eta\}+o(1))n}.
\]
Taking $q\eta<\delta/2$, the oracle error is exponentially small
relative to $2^{-dn/2}$.

\paragraph{Recovery and cost.}
A prescribed shell point is isolated among the points up to $r_0R$
except with probability at most $2^{-\xi n/2+o(n)}$ on the good count
event. Nonzero prime multiples are too long. For an isolated point
the far contribution and the oracle error permit the rounding of
Section 3. As in Section~\ref{sec:assembly}, repeat with a fixed number
of fresh hashes to isolate every point somewhere. Amplify the oracle
separately by taking medians on the union of its sparse supports.
The high-probability estimates are needed just once per call and
channel. The same marginal shift argument, precision bounds and
cutoffs apply over any fixed number of levels.

Each step costs exponent at most
$a\tau+(1-a)(H(m,c)+\delta)$. At $c=m$ and $\delta=0$ this is the
maximum of two affine functions of $m$, with slopes $1+a$ and
$2-(1-a)q/2$, both nonnegative. Its maximum for $g\le m\le\beta$
is therefore at $\beta$. By continuity we can choose $m_0-\beta$,
$\delta$ and a fixed downward step sufficiently small to stay within
the stated slack, shortening the last step to end at $g$. The terminal
cost is $J(g)$ by \eqn{sieve}. This proves \eqn{normtrade}.
\qed\end{proof}

\section{A binary quotient and simultaneous parity tests}\label{sec:binary}
We can work entirely with a binary quotient at the first Fourier
level. This identifies $v$ and $-v$ in every bucket. An odd weight
turns their joint contribution into a common sine times an integer.
This gives a direct Walsh algorithm and a reduction to a problem
about a single binary matrix with several right-hand sides.

\subsection{The binary transform}
Use Section 5 with $m=m_0$ unless indicated otherwise, fix a shortest vector $v$ of $L$, and
put $k=\lfloor\tau n\rfloor$, $N=2^k$. For this section set
\[
  l=\log_2(\e z),\quad d=d(z),\quad c=\tau+l-m,\quad
  a=\tfrac34\sqrt2,\quad A=\log_2 a .
\]
We use $0.46\le z\le0.481$, $0.4064<\tau<0.457$, $c>d$ and
$l+A>d$. Take a uniformly random surjection
$h:M/2M\to\mathbb F_2^k$, also viewed as a map on $M$,
and let $D=(\ker h)^*$. The labels $j\in\mathbb F_2^k$ on $D/M^*$
are defined by $\ex(\ip{x}{y-u})=(-1)^{h(x)\cdot j}$ for $x\in M$,
$y\in u+D$. The identity in Section 3 now uses Walsh characters,
by orthogonality on the quotient. A fixed subspace of dimension $t$
is in the kernel with probability at most $N^{-t}$, by exposing an
ordered independent tuple in a uniform codimension-$k$ subspace.

\begin{proposition}[Binary first level]\label{prop:walsh}
The one-level bound $(0.40730,0.393400)$ of Table~\ref{tab:cost}
also holds using one shifted list, real first derivatives and
Walsh transforms. The transform needs no complex roots of unity.
\end{proposition}

\begin{proof}
With high probability $\lambda_1(M)\ge 3R/4$, since
$2^m\cdot3/4<1$ in Section 5. Control of $D$ follows as there,
with exceptional term $\rho_{s/2}(M)$ for $s=N^{1/n}g_M<2g_M$.
When the child is terminal, the exceptional term in \eqn{var}
is now $\sum_{x\in M\setminus\{0\}}|K_P(2x)|^2$. Its expectation
on the minimum event is at most
\[
     2^{(\tau-1)n+o(n)}(P/\gh_D)^{-n}.
\]
Indeed in units of $\gh_M$ the cumulative count in expectation
is at most $2^{o(n)}r^n$ for $r\ge 3R/(4\gh_M)$. In \eqn{tail}
use $\e w=2(P/\gh_D)N^{-1/n}r$ and sum on annuli of ratio $1+1/n$.
The regular part of \eqn{var} is unchanged. Markov gives the
variance event needed by Section 7.

\paragraph{The exceptional parity class.}
Write $W_x=(1+\norm{x}^2/R^2)|K(x)|^2$, using the original taper.
For every class $C$ of $M/2M$ and $t\ge a$,
\begin{equation}\label{eq:parcount}
       \#(C\cap B(tR))\le\poly(n)(t/a)^n,\qquad
       \sum_{\substack{x\in C\\\norm{x}>aR}}W_x
                  \le 2^{-(l+A)n+o(n)} .
\end{equation}
Lift the ball to a hemisphere of radius $tR$ in one more dimension.
The separation is at least $3R/2=\sqrt2 a R$.
In a cap of angular radius $\arcsin(a/t)$, projections perpendicular
to its axis have pairwise nonpositive inner products. There are at most
$2n$ nonzero projections and at most one zero. For the former, normalize
the vectors and use the Gram matrix. Its squared Frobenius norm is at
most twice its trace since $s^2\le-s$ for $-1\le s\le0$ and the sum of
all entries is nonnegative. The rank bound gives the claim.
The cap fraction is at least $(a/t)^n/\poly(n)$ by integrating in the
sine of the polar angle. Average over the axis and then sum
\eqn{gradtail} over annuli to obtain \eqn{eq:parcount}.

If $x\equiv v\bmod 2M$ and $x\ne\pm v$, both $(x\pm v)/2$ are
nonzero lattice points. The parallelogram identity forces
$\norm x^2\ge(5/4)R^2>a^2R^2$. Thus apart from the two desired terms
the total energy of this parity class is exponentially smaller than
$|K(v)|^2$. All other classes collide with $h(v)$ with probability
at most $1/N$. Their expected contribution is bounded by
$2^{-cn+o(n)}$ by Section 5. These estimates apply before sampling
the uniform shift $u\bmod M^*$.

\paragraph{Reading an integer direction.}
For a vector $w$ in a short basis of $M^*$ use the real weight
$G_w=\partial_w f/(2\pi)$. Let $B_b(w,u)$ be the sum of this
weight times $(-1)^{b\cdot j}/(N\det M)$ over the labelled list.
By the Fourier identity, for $b_*=h(v)$,
\begin{equation}\label{eq:binarysignal}
 B_{b_*}(w,u)=-2K(v)\ip{w}{v}\sin(2\pi\ip{v}{u})
                    +O(|K(v)|2^{-\kappa n})
\end{equation}
with high probability for some fixed $\kappa>0$. Indeed the multiplier
is $i_{\rm c}\ip{w}{x}$, and Parseval in $u$ bounds the mean squared
error using the preceding energies and $R\norm w=2^{O(\log^2 n)}$.
Use Markov and a union bound over the basis. The sine is of magnitude
at least $1/n$ with probability $1-O(1/n)$.

Set $a_i=\ip{w_i}{v}$ for the dual basis $(w_i)$ and take
$B_0=2^{O(\log^2 n)}$ bounding all $|a_i|$. The integer vector is
primitive since $\lambda_1(M)\ge3R/4$. In each bucket divide by a
component of largest magnitude. In the desired bucket this recovers
the ratios $a_j/a_i$ to exponentially small error. Distinct rationals
of denominator at most $B_0$ differ by at least $B_0^{-2}$. Clear
denominators and remove the gcd to recover the vector up to sign.
Verify the result in $L$. Skip negligible denominators as in Section 3.

Take $\tau=0.40730$, $z=0.4792742$ as in Section 8. Splitting the
binary coordinates into two blocks as in Section 3 gives the same
time and space bounds, including the terminal list. Walsh additions
and subtractions suffice after computing the real weights.
\qed\end{proof}

\subsection{A binary list problem}
For $N=2^k$, let $F$ be an arbitrary $s\times k$ binary matrix
and let $y_1,\ldots,y_r$ be binary words of length $s$. Define
\begin{equation}\label{eq:bincorr}
 C_i(b)=s-2\,\operatorname{dist}_{\rm Ham}(Fb,y_i),\qquad
 P(b)=\min_{1\le i\le r}|C_i(b)|,\qquad b\in\mathbb F_2^k .
\end{equation}
Thus a word and its complement are equally good. Rows can repeat.
Given that at most $N^\omega$ assignments have $P(b)\ge\Theta/2$,
report every assignment with $P(b)\ge\Theta$ and none with
$P(b)<\Theta/2$. Here $\omega$ denotes the output exponent in the table,
with $s=\lfloor N^\iota\rfloor$ and $\Theta=N^t$.
The promise concerns simultaneous agreement. A single word may
admit many more candidates.

\begin{theorem}[Conditional binary reduction]\label{thm:binary}
For any row of Table~\ref{tab:binary}, a bounded-error algorithm for
\eqn{eq:bincorr} in time $N^{\alpha+o(1)}$ implies classical
randomized worst-case SVP time exponent
$\max\{J(c),\tau\omega,\tau\alpha\}$. In particular the first row
requires only two words. The last row allows time $N^{0.967+o(1)}$
for a bound below $0.4$.
\end{theorem}

\begin{table}[htbp]
\caption{Binary reductions. The last column assumes the time exponent
$\alpha$ in the preceding column. All input parameters are exact.
No sublinear reporting algorithm is assumed elsewhere in the paper's
unconditional bounds.}\label{tab:binary}
\centering
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Words $r$ & $\tau$ & $z$ & $\iota$ & $t$ & $\omega$ & $\alpha$ & SVP at most\\
\midrule
2  & .4560 & .460 & .8395 & .4509 & .876 & .876 & .399456\\
3  & .4353 & .465 & .8678 & .4495 & .909 & .909 & .395688\\
17 & .4130 & .474 & .9275 & .46475 & .964 & .967 & .399540\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We first bound the number of simultaneous false candidates. For parity
classes $C$ put $w_C=\sum_{x\in C:\norm x>R}W_x$. For the chosen
integer $r\ge2$ write $E_j=\sum_C w_C^j$. With arbitrarily small
fixed slack in all exponents, with high probability
\begin{equation}\label{eq:parpower}
        E_1\le 2^{(m-l)n},\qquad E_r\le 2^{(m-rd)n}.
\end{equation}
The first estimate is the energy bound of Section 5.
For $R<\norm x\le aR$ there are only polynomially many points per
class by \eqn{eq:parcount}, so it suffices to sum $W_x^r$.
On an annulus of relative radius $u$ with $zu\le0.499$, the
exponent after subtracting $m$ is at most
$\log_2 u-rd(zu)+o(1)$ by Section 5 and spherical averaging.
It decreases since $1-s(z)>1/2$. Beyond this range \eqn{gradtail}
gives $\log_2 u-r\log_2(\e zu)+o(1)$, starting below $-rd$ for all
rows. Use Markov. For the part above $aR$ bound the sum of $r$th
powers by $E_1$ times the maximum tail mass to power $r-1$.
This suffices since
\[
                  r(d-l)<(r-1)A
\]
for each row. Combining the two parts costs at most $2^{r-1}$.

\paragraph{Hashing the class energies.}
Let $V_b=\sum_{C:h(C)=b}w_C$. We claim
\begin{equation}\label{eq:binoccupancy}
 \E_h\sum_b V_b^r \le O_r(1)\big(E_r+N^{1-r}E_1^r\big).
\end{equation}
Expand in ordered tuples of classes, and group by affine rank $j$.
Choose a heaviest member first and extend to an affine basis of
$j+1$ tuple positions. The other $r-j-1$ positions each have at
most $2^j$ choices and weight at most that of the first member.
The probability of a common hash is at most $N^{-j}$. Hence the
contribution is at most $O_r(1)N^{-j}E_1^j E_{r-j}$. By H\"older
this is bounded by the geometric interpolation of the two endpoints
in \eqn{eq:binoccupancy}, up to the constant.

Take $r$ independent shifts $u_1,\ldots,u_r$ for the same hash.
Exclude the at most $2^{(m+o(1))n}$ hashes of points of norm at most
$R$, allowing arbitrarily small exponent slack. Conditional on $M,h$,
Parseval bounds $\E_{u_j}|B_b(w,u_j)|^2$ by $2^{o(n)}V_b$ at every
remaining $b$, also for short integer combinations of the $w_i$
of norm at most $2^{O(\log^2 n)}/R$. By independence and Markov,
the expected number over hashes and shifts of these $b$ with all $r$ magnitudes at least
$|K(v)|/n^4$ is at most
\[
 2^{rdn+o(n)}\E_h\sum_b V_b^r
       \ \le\ 2^{(\max\{m,\tau-r(c-d)\}+o(1))n},
\]
again with arbitrarily small slack on the good lattice event. These
are estimates for ideal transforms before imposing any success event
on the lists. In every row
\begin{equation}\label{eq:binconditions}
 \max\{m,\tau-r(c-d)\}<\tau\omega,\qquad
 c<\tau\iota<2\tau t,\qquad \tau t<c-d/2 .
\end{equation}
Markov gives the output cap simultaneously for $2^{O(\log^2 n)}$
specified tests.

\paragraph{Writing the words.}
Use the same $r$ shifts for every test. Concatenate their lists of
labels as the rows of $F$, padding with zero rows to length $s$.
This fits by tiling and \eqn{eq:binconditions}. In word $j$ assign
independent signs $(-1)^{y_{j,\nu}}$ to the rows. For its own block
give the sign for point $y$ mean
\[
             \frac{n^3\Theta\, G_w(y)}{2K_R N\det M},
       \qquad K_R=K(R\theta),\quad \norm{\theta}=1,
\]
and elsewhere use mean zero. These are valid biases by the last
inequality of \eqn{eq:binconditions} and the derivative bound.
In fact their absolute values are at most
$2^{(\tau t-c+d/2)n+o(n)}$. The known $K_R$ can be computed to
relative error $o(1)$ in polynomial time. Expand the Fourier exponential
at argument $O(n)$ through degree $n^2$, integrating polynomial
moments of the shell. The remainder is $2^{-\Omega(n^2\log n)}$,
and polynomially many guard bits cover cancellation.
The expected correlation for word $j$ over the coins is
$n^3\Theta B_b(w,u_j)/(2K_R)$. Hoeffding and a union bound over
all words, assignments and tests give simultaneous deviations
$o(\Theta)$ since $\Theta^2/s$ grows exponentially. The ratio
$K(v)/K_R=1+O(1/n)$ by uniform Debye asymptotics. Consequently
every assignment reaching $\Theta/2$ in all words either lies among
the excluded hashes or passes the preceding magnitude tests.

\paragraph{Decoding by absences.}
With probability $1-O(r/n^2)$ all $r$ target sines have magnitude
at least $1/n^2$. On this common event, \eqn{eq:binarysignal} and
linearity show that $b_*$ must be reported if $\ip{w}{v}\ne0$ and
must be absent if $\ip{w}{v}=0$. Start with the union of the reports
for the basis vectors. For each candidate take the first index $i$
where it was reported as pivot. For every $j$ test
$w=h' w_j-g'w_i$ with $1\le h'\le B_0$ and $|g'|\le B_0$.
An absence at $b_*$ means exactly $a_j/a_i=g'/h'$. All these tests
for all possible pivots are made in advance, with the same matrix.
Reconstruct primitive integer coordinates as before. Discard
inconsistent candidates and verify the rest directly in $L$.

There are only $2^{O(\log^2 n)}$ tests. Amplify the reporting routine
with independent coins and sparse majority, capping time and list
length. The strict margins tolerate finite precision as in Section 8.
The cost of constructing the words is covered by $\tau\omega$ since
$\iota<\omega$. This proves the claimed bound.
\qed\end{proof}

\subsection{One binary problem for arbitrarily small gains}\label{sec:binlimit}
Take $r=k$ words, $s=\lfloor N^{0.974}/k^2\rfloor$ rows, threshold
$\Theta=N^{0.487}$ and cap $N^{0.974}$ in \eqn{eq:bincorr}.

\begin{corollary}\label{cor:binlimit}
Any fixed running-time exponent $\alpha<1$ for this problem yields
a classical worst-case SVP time exponent strictly below $T_*$.
\end{corollary}

\begin{proof}
Use a binary root and ordinary cyclic transforms below it.
Choose fixed $c<\beta$ sufficiently close to $\beta$, then $m>\beta$
close to $\beta$ and $z<z_c$ close to $z_c$. Put $\tau=m+c-l$.
By continuity we can achieve
\[
  \max\{\alpha,0.974\}\tau<T_*,\qquad
  m<0.974\tau,\qquad d<c<0.974\tau,\qquad 0.39<c<\beta .
\]
Indeed $\tau\to T_*$ and $\beta<0.974T_*$. The strict parity tail
conditions persist since $2(\beta-\log_2(\e z_\beta))<A$.
Choose a fixed integer $r_0\ge2$ large enough that
$\tau-r_0(c-d)<0.974\tau$. Bound the number of simultaneous hits using
only the first $r_0$ words. The moment constants are thus independent of
$n$. The target survives all $k$ words by the common sine bound, with
failure probability $O(k/n^2)$ in that step.

To ensure legal biases, repeat every row of each active block
\[
     \left\lceil 2^{(\max\{0,\,0.487\tau-c+d/2\}+\delta)n}\right\rceil
\]
times, dividing its bias by the same number and using fresh coins.
For sufficiently small fixed $\delta>0$ these biases are valid and
the blocks fit, since $\max\{c,0.487\tau+d/2\}<0.974\tau$.
Pad as before. Now $\Theta^2/s\ge k^2$ still suffices for simultaneous
concentration. Use Sections 8 and 9 below the root, with any fixed
time exponent strictly between $\max\{F(c),J(0.39)\}$ and $T_*$.
Such an exponent exists since $F$ increases near $\beta$.
The lattice $D$ is controlled and each requested translate is marginally
uniform. The terminal variance calculation is needed only at the last
cyclic level. This proves the claimed strict gain. Its size depends on
$\alpha$ and the cost of the cyclic levels.
\qed\end{proof}

\subsection{Computing only sums of products}\label{sec:binprod}
For the actual lattice inputs there is a more specific computational
task. It no longer asks for simultaneous threshold decisions or even
assumes a cap on the number of large coefficients.

Use any row in Table~\ref{tab:binary} and let $P=2^{\lfloor\alpha k\rfloor}$,
$Q=N/P$. The inputs are $r$ lists of at most $s$ signed binary
vectors each, with repetitions allowed. Put $X_j(b)=\sum_{(x,\xi)
\text{ in list }j}\xi(-1)^{b\cdot x}$, where $\xi=\pm1$.
Write $b=(b_1,b_2)$ using the first $\log_2 P$ bits as prefix.
The required output consists of $P$ numbers
\begin{equation}\label{eq:binprod}
      D_{b_1}=\sum_{b_2}\prod_{j=1}^r X_j(b_1,b_2).
\end{equation}
For example, the first row asks for approximate inner products
of two groups of $Q$ coefficients at each prefix.

\begin{proposition}[Conditional]\label{prop:binprod}
Suppose \eqn{eq:binprod} can be estimated in $P N^{o(1)}$ time with
additive error at most $N^{rt}$ per prefix. Success probability $2/3$
for each fixed prefix on every input suffices. Then the last column
of Table~\ref{tab:binary} holds for that row.
\end{proposition}
\begin{proof}
Use the active blocks of the sign construction,
one independent list per shift, without padding. A single trial uses
a uniform random change of basis on the output of $h$, with the
contragredient change on the input labels. Equivalently, choose a
uniform surjection $\pi$ onto the prefix space after choosing $h$.
Only the prefix partition matters, so the following sums use the original
fine indices with $\pi$ specifying the partition.
The prefix of interest is $\pi(b_*)$.

Remove from each $X_j(b)$ the conditional mean contributions of
points of norm at most $R$, retaining the coin noise. Denote the
result by $Y_j(b)$. This removal is for the analysis only.
Given $M,h$, the $Y_j$ are independent between lists. The coefficients
for distinct $b$ within one list are orthogonal in expectation. Indeed
translating the uniform shift by a fixed element of $D$ preserves
the physical list and its coin laws, and translates every label by
the same binary vector. The removed terms transform by the same
character. Averaging over translations annihilates each cross term.
Moreover
\[
  \E |Y_j(b)|^2\le
           2^{o(n)}\big(2^{cn}+\Theta^2\,2^{dn}V_b\big).
\]
The first term bounds the expected conditional variance of the coins
by the mean list length. The other is Parseval applied to the remaining
conditional mean. These arguments use uncapped ideal lists and require
no conditioning on a successful enumeration.

With high probability no point of norm at most $R$ except $\pm v$
has prefix $\pi(b_*)$. This uses $\alpha\tau>m$, the exceptional
class argument and a union bound. Remove the entire fine bucket $b_*$
temporarily. For the other terms in its prefix, the expected squared
sum of the products of the $Y_j$, divided by $\Theta^{2r}$, is at most
\[
 \frac{2^{o(n)}}P
 \left[N(s/\Theta^2)^r+2^{rdn}\E_h\sum_b V_b^r\right] .
\]
Indeed orthogonality leaves only diagonal terms and the chance
that a distinct bucket joins the target prefix is at most $1/P$.
Use \eqn{eq:binoccupancy} and \eqn{eq:binconditions}. The second
term after division by $P$ is exponentially small. So is the first,
since every row satisfies
\begin{equation}\label{eq:scorebudget}
        1-r\Delta<\alpha,\qquad \Delta=2t-\iota .
\end{equation}
Apply Markov before intersecting with the prefix isolation event.
On that event the products just bounded are precisely the off-target
products in \eqn{eq:binprod}.

At $b_*$ itself the sign and sine estimates in
Theorem~\ref{thm:binary} give $|X_j(b_*)|\ge n\Theta/2$ for all $j$
if $\ip{w}{v}\ne0$, and $|X_j(b_*)|=o(\Theta)$ for all $j$ otherwise.
This holds for every test simultaneously, with $\kappa$ in
\eqn{eq:binarysignal} reduced if necessary. Thus an estimated magnitude
above $2\Theta^r$ at the target prefix identifies a nonzero inner
product, and a magnitude below it identifies zero. Use the same
reconstruction with prefixes as keys. Independent medians amplify
the approximation for all $P$ prefixes and all tests with polynomial
overhead. The exponent is $\max\{J(c),\alpha\tau\}$ as claimed.
\qed\end{proof}

\paragraph{The computation left open.}
Let $A_j$ be the signed count array of list $j$.
By character orthogonality, \eqn{eq:binprod} is $Q$ times the
prefix Walsh transform of the XOR convolution
$(A_1*\cdots*A_r)(x_1,0)$. For two lists, the suffixes of a contributing
pair must agree. In the first row, $s=N^{0.8395+o(1)}$,
$P=N^{0.876+o(1)}$, $Q=N^{0.124+o(1)}$, and the allowed error
$N^{0.9018}$ is larger than $\sqrt Q\,s=N^{0.9015+o(1)}$.
This comparison specifies the error scale. A bound on an average
prefix alone could miss the desired prefix. Computing every $X_j$
by the full Walsh transform still takes $N^{1+o(1)}$ time.

\section{Weak Fourier bias in explicit lists}\label{sec:weak}
The cyclic problem of Definition~\ref{fixed} includes samples with
one hidden weak character. This section examines the information
that survives certain compressions and low-degree tests. These
restrictions do not apply to arbitrary algorithms or specifically to
the binary inputs constructed from lattices.

For sufficiently large lengths in Definition~\ref{fixed}, put
$N=M'$, $\Theta=N^{0.487}$, $m=\lfloor\Theta^2/(256\ln N)\rfloor$
and $\lambda=2\Theta/m$. Take the input to be $m$ independent residues.
They are drawn either uniformly or with probabilities
\[
 P_b(x)=N^{-1}(1+2\lambda\cos(2\pi bx/N)),\qquad
 b\in\{1,\ldots,B\},\quad B=\lfloor(N-1)/2\rfloor.
\]
Let $U$ denote the uniform law. With high probability the spectrum
of the counts is above $\Theta$ precisely at zero for $U$, and at
$0,\pm b$ for $P_b$, and is below $\Theta/2$ everywhere else. Indeed,
the mean is $m$ at zero and in the second case $2\Theta$ at $\pm b$,
and vanishes elsewhere. Hoeffding's inequality bounds the probability
of any error larger than $\Theta/3$ by
$4N\exp(-\Theta^2/(36m))=o(1)$. The expected squared count norm is at
most $m+2m^2/N=o(\Theta^2)$, proving the other promise by Markov.

\paragraph{One compression per sample.}
Suppose the $i$-th sample is replaced by one of $r_i$ symbols
through a fixed map $h_i$. Keep the sample order and allow arbitrary
postprocessing. For
$h_iP$ denoting the image law and $D$ relative entropy in nats, we have
\[
 \frac1B\sum_b D(h_iP_b\Vert h_iU)
       \le\frac{2\lambda^2(r_i-1)}B .
\]
Indeed $D$ is bounded by chi-squared divergence. For the latter the
density difference is the conditional expectation of
$2\lambda\cos(2\pi bx/N)$ given $h_i$. The normalized cosines are
orthonormal and the projection on centred functions of $h_i$ has
rank at most $r_i-1$. Add the bounds by independence, allowing public
randomness independent of the data. This bounds the mutual information
with the hidden uniform $b$. By Fano's inequality, constant-probability
recovery needs $\sum_i r_i=\Omega(B\ln N/\lambda^2)=\Omega(mN)$.
In particular, folding all samples modulo one modulus $N^{1-\delta}$
for any fixed $\delta>0$ loses too much information. This bound concerns
one nonadaptive encoding per sample and leaves algorithms with access
to the original residues unrestricted.

If the encoding at step $i$ may depend on earlier encoded symbols,
the same order holds up to a logarithm. Under the null transcript
law $Q$ the next map is independent of the hidden $b$. For the
alternative transcript law $Q_b$, the chain rule gives
\[
  \frac1B\sum_b D(Q\Vert Q_b)
     \le\frac{2\lambda^2}{B(1-2\lambda)}
                     \sum_i(r_i-1).
\]
Indeed use the reversed chi-squared bound at each step, since every
alternative cell probability is at least $1-2\lambda$ times its null
value. Include the random seed in the transcript. The mean recovery
probability is at most $1/B$ plus the mean total variation distance
from the null. Pinsker and Jensen therefore require
$\sum_i r_i=\Omega(mN/\ln N)$ for constant success. This assumes a
fixed bound $r_i$ on the alphabet size over all histories.

\paragraph{Noisy regression on product groups.}
Suppose Definition~\ref{fixed} admits time $N^{\alpha+o(1)}$ where
$N=M'$ and $\alpha\ge0.974$. Take integers $q=q(d)$ with $\log q/\log d\to\infty$,
$V=q^d$, $W=qd^3$, and choose $N=4p$ of the required form with
$W^d\le p=O(W^d)$. Thus $N=V^{1+o(1)}$. Put
$\mu=4\Theta/m$.
Consider independent samples $(x,y)$ with $x$ uniform in $\Z_q^d$,
$|y|=1$ and
\[
           \E[y\mid x]=\mu\ex(\ip{s}{x}/q)
\]
for an unknown $s\in\Z_q^d$. This includes $y=\ex((\ip{s}{x}+e)/q)$
with independent noise $e$ such that $\E\ex(e/q)=\mu$.
We can identify $s$ with high
probability in $V^{\alpha+o(1)}$ time from $m=V^{0.974+o(1)}$ samples. The bias is $\mu=V^{-0.487+o(1)}$.

Indeed, map $x$ to $l=\sum_{i=0}^{d-1}x_i W^i$ using representatives
in $[0,q)$. Use the four-position rule of Section~\ref{sec:fixed}
with $s_y=y\ex(l/(4p))$, once per sample. At frequency $4b+1$ the
expected coefficient is
\[
       2\Theta\,\E_x\ex(\ip{s}{x}/q-bl/p).
\]
For $t\in\Z_q^d$ set $b(t)=\lfloor p\sum_i t_i/(qW^i)\rceil$.
The phase $b(t)l/p$ differs from $\ip{t}{x}/q$ modulo one by
$O(d^{-2})$. Products with higher powers of $W$ give integers,
lower powers contribute at most $d(q-1)/(W-1)$, and rounding costs
at most $l/(2p)$. Given any reported $4b+1$, recover a putative $t$ by
rounding $qW^{d-1}b/p$ and expanding in base $W$, then check the
encoding. Rounding is unique since $qW^{d-1}/p\le d^{-3}$. By character orthogonality the only canonical coefficient
with mean above $\Theta$ in magnitude is the one for $s$, and all
other canonical means are $o(\Theta)$.

To check the promises, the expected squared count norm is at most
$m+m^2/V=o(\Theta^2)$. Concentration as above
allows errors at most $\Theta/3$ everywhere. Parseval bounds the number
of means above $\Theta/6$ in the class $4b+1$ by $144p/V=N^{o(1)}$.
The class $4b+3$ is its conjugate mirror and $4b+2$ has mean zero.
In the remaining class the means divided by $m$ equal
$\prod_i D_q(W^i b/p)$ with $D_q(u)=q^{-1}\sum_{a=0}^{q-1}\ex(-au)$.
Partition $b/p$ into $W^d$ base-$W$ cells with digits $r_i$.
The factor for digit $r$ is bounded by
$\min(1,W/(2q\min(r,W-1-r)))$, using one at the endpoints, by
the geometric sum formula. Each cell has at most $2p/W^d$ grid
points. Summing over independent digits bounds the total absolute
sum of normalized means by $2p\,(O(\log W)/q)^d=N^{o(1)}$.
Thus only $N^{0.487+o(1)}$ means in this class can reach $\Theta/6$.
This establishes both promises. Standard amplification completes
the reduction. $O(\log N)$ bits of precision suffice for $y$, since a perturbation of size $N^{-2}$ changes all allocation probabilities together by $O(mN^{-2})$.

For one example where this sample count is necessary up to constants,
take $\Pr(e=j)=(1+2\mu\cos(2\pi j/q))/q$. Relative to a uniform
pair each observation has relative entropy at most $2\mu^2$ by the
chi-squared bound. For a uniform secret Fano's inequality therefore
requires $\Omega(\ln V/\mu^2)=\Omega(m)$ samples for constant success.

\paragraph{Families of scores on the entire list.}
A hidden peak may produce a large score with unpredictable sign.
The following estimate addresses magnitudes, allowing even a
different direction in a fixed score space for each $b$.

\begin{proposition}\label{prop:polypeak}
Let $\mathcal V$ be a $K$-dimensional complex subspace of the span of
functions of at most $d=o(\ln N)$ sample positions.
Write $\|\cdot\|_0$ and $\|\cdot\|_b$ for the norms in $L^2(U^{\otimes m})$
and $L^2(P_b^{\otimes m})$. Except for $K N^{o(1)}$ indices $b$,
simultaneously for all $f\in\mathcal V$,
\[
                     \|f\|_b=(1+o(1))\|f\|_0.
\]
Thus a criterion requiring a score with $\|f\|_0>0$ and
$\prb_b\{|f|\ge3\|f\|_0\}\ge1/2$ for a positive fraction of $b$
needs $K\ge N^{1-o(1)}$.
\end{proposition}
\begin{proof}
Suppose $d\ge1$. Decompose $f=\sum_{S\subseteq[m],\,|S|\le d} f_S$
orthogonally under the uniform law, splitting every coordinate into
its mean and its mean-zero subspace. Each $f_S$ is centred in every
coordinate of $S$ separately and constant in the others.

Write each uniform-centred factor as its $P_b$-centred part plus
its $P_b$-mean. The first map has operator norm at most
$\sqrt{1+2\lambda}$ between the single-coordinate $L^2$ spaces.
The second is contraction against $\sqrt2\lambda u_b$, where
$u_b(x)=\sqrt2\cos(2\pi bx/N)$ form an orthonormal family.
By orthogonality for different $S$, the sum of terms with no contraction
has planted norm at most $(1+2\lambda)^{d/2}\|f\|_0$.
Let $C_b f$ be the remaining terms.

For exactly $r\ge1$ contractions, group terms by their surviving set
$T\subseteq S$. Different $T$ are orthogonal under $P_b^{\otimes m}$.
For fixed $T$ there are at most $\binom mr$ choices of the contracted
set. Apply Cauchy--Schwarz to their sum, bound the surviving operators
by their norms, and then use Bessel's inequality as $b$ varies on
the orthonormal family $u_b^{\otimes r}$. Each $f_S$ occurs with
at most $\binom dr$ choices of the contracted coordinates. Summing
over $r$ by Cauchy--Schwarz gives
\[
 \sum_{b=1}^B\|C_b f\|_b^2
   \le d(1+2\lambda)^d\sum_{r=1}^d
       \binom mr\binom dr(2\lambda^2)^r\|f\|_0^2
   \le N^{o(1)}\|f\|_0^2 ,
\]
since $\binom dr\le 2^d$, $\binom mr\le (\e m/r)^r$ and
$m\lambda^2=O(\ln N)$. Indeed $(C\ln N/r)^r=N^{o(1)}$ uniformly
for $1\le r\le d=o(\ln N)$ and fixed $C>0$.
Sum over a null-orthonormal basis of $\mathcal V$ to bound the sum
of squared operator norms of $C_b$ by $K N^{o(1)}$.
At most $K N^{o(1)}$ of them exceed $1/\ln N$ in operator norm.
For every other $b$, the uncontracted norm also has lower bound
$(1-2\lambda)^{d/2}\|f\|_0$. Indeed on each coordinate
$\inf_c\E_b|g-c|^2\ge(1-2\lambda)\inf_c\E_U|g-c|^2$.
Both factors tend to one, so the two triangle inequalities suffice.
\qed\end{proof}
The conclusion applies in particular to degree-$d$ polynomials in all
counts, including scores computed by rectangular matrix multiplication.
It concerns the stated second-moment criterion. A score space chosen
from the data or a nonlinear decision using many individually weak
scores need not obey it.

\paragraph{A common feature space.}
Suppose every $f_S$ lies in $H^{\otimes |S|}$ for one $h$-dimensional
subspace $H$ of centred single-position functions. This holds, for example,
for products of linear statistics on disjoint sample blocks using the
same feature space $H$. For fixed $b$ let
$\theta_b=\|\operatorname{proj}_H u_b\|_{L^2(U)}^2$.
The same proof without summing over $b$ bounds
$\|C_b f\|_b^2$ by the displayed middle expression with
$\lambda^2$ inside the sum replaced by $\lambda^2\theta_b$.
For any $d$ polynomial in $\ln N$ this bound is $o(\|f\|_0^2)$
if $\theta_b\le N^{-\delta}$ for any fixed $\delta>0$, by
$\binom mr\binom dr\le(md)^r$. Since $\sum_b\theta_b\le h$,
the same criterion for a positive fraction of $b$ requires
$h\ge N^{1-o(1)}$, regardless of $K$. Repeated use of the same
sample in a product need not preserve this feature-space condition.

\subsection{A sharp dimension bound for binary scores}\label{sec:scorebinary}
The degrees $2,3,17$ in Section~\ref{sec:binprod} have another
interpretation. Consider the reporting problem with entries of
Table~\ref{tab:binary}. Choose each row $x$ of the matrix uniformly
and independently. For a hidden $b$, take the same sign $y$ in every
response column on that row, with
\[
              \E[y\mid x]=\lambda(-1)^{b\cdot x},\qquad
              \lambda=2\Theta/s .
\]
Here $y$ denotes a sign, using $+1$ for bit zero. Under the null
the signs are uniform independent of the rows. Hoeffding gives the
promises with high probability and a unique required answer in the
planted case. This uses $s\lambda^2=4N^{\Delta+o(1)}$ and $\Delta>0$.
There is no assertion that a random lattice gives this law.

\begin{proposition}\label{prop:sharpdegree}
For a fixed interaction degree $j\ge1$ in the independent row
observations $(x,y)$, the least dimension of a fixed score space
satisfying the magnitude criterion of Proposition~\ref{prop:polypeak}
for a positive fraction of hidden assignments is
\[
                      N^{\max\{0,1-j\Delta\}+o(1)} .
\]
Thus at dimension at most $N^{\alpha+o(1)}$ the smallest such
degree in the three rows is respectively $2,3,17$.
\end{proposition}
\begin{proof}
The density on one observation is $1+\lambda u_b$ with the
orthonormal functions $u_b(x,y)=y(-1)^{b\cdot x}$ under the null.
Repeat the contraction argument of Proposition~\ref{prop:polypeak}
with $s$ observations. For fixed $j$, the sum of squared contraction
norms for one normalized score is $O_j((s\lambda^2)^j)$.
Consequently a dimension $K$ permits the stated criterion for at
most $K N^{j\Delta+o(1)}$ assignments.

For the converse, split the observations into $j$ disjoint blocks of
size $m'=\lfloor s/j\rfloor$, ignoring leftovers. Write $Z_{a,b}$
for the sum of $u_b$ over block $a$ divided by $\sqrt{m'}$.
Partition the $N$ assignments into groups of size at most
$\min(N,\lfloor N^{j\Delta}/\ln N\rfloor)$, filling all but possibly
the last group. For each group $G$ use one score
\[
                 f_G=\sum_{b\in G}\prod_{a=1}^j Z_{a,b}.
\]
It has null squared norm $|G|$. When the hidden assignment belongs
to $G$, its term is $(1+o(1))(\sqrt{m'}\,\lambda)^j$ with high
probability by Chebyshev. Every other term is centred and these
terms remain mutually orthogonal, of norm one, since $y^2=1$
and $x$ stays uniform. Their sum has squared norm $|G|-1$.
The desired term dominates $\sqrt{|G|}$ by a diverging factor, so
the criterion holds with probability tending to one.
The number of groups gives the matching upper bound.
Finally $1-r\Delta<\alpha<1-(r-1)\Delta$ in each row.
\qed\end{proof}

This is an exact exponent for the dimension criterion on this
distribution. It neither lower-bounds the time of a general algorithm
nor supplies a fast way of evaluating the scores. In particular
the planted family addresses the general reporting task, while
Proposition~\ref{prop:binprod} uses the joint distribution of shifted
lattice lists to obtain its guarantee.

\section{A bound for direct grouped pair searches}\label{sec:direct}
There is a complementary obstruction for a direct approach inspired by
the final search of HKKL \cite[Section 7]{hkkl}. We specify a continuum
cost model. It allows asymmetric filters and arbitrary complex scores of
bounded rank. The obstruction uses the fourth moment of a bipartite graph
and the exact rectangular matrix multiplication exponent.

\paragraph{Model.}
Measure lengths in units of the prepared Gaussian heuristic radius. Put
$s=2^\beta$, $\beta=\tfrac12\log_2(2\e/\pi)$,
$\mu(dx)=dx/V(1)$ and $A=\AAa_s$, so $\mu(A)=2^{\beta n+o(n)}$.
A test has two list intensities
$\lambda(dx)=p(x)\mu(dx)$ and $\lambda'(dy)=q(y)\mu(dy)$,
where $0\le p,q\le1$. This includes arbitrary measurable filters and
independent thinning. Its score $F\in L^2(\lambda\times\lambda')$ is a sum
of $D$ separable terms $f_i(x)g_i(y)$ and its detection threshold is
$\tau>0$. Define
\[
  E=\{(x,y):x-y\in A,\ |F(x,y)|\ge\tau\},\qquad
  m=(\lambda\times\lambda')(E),\qquad
  W=\|F\|_2^2/\tau^2 .
\]
The representation credit is $m/\mu(A)$. Indeed this is the mean over
$z$ uniform in $A$ of $\int\mathbf1_E(x,x-z)p(x)q(x-z)\,d\mu(x)$.
The noise budget $W$ charges the full independent pair profile, including
differences outside $A$. The model asks for total credit at least
$2^{-o(n)}$ and charges each test separately at least
\[
                         D^{7/16}W^{7/8}.
\]
It allows exponentially many tests and rare successes.

This charge is a relaxation of the following dense multiplication rule.
Use $U,V'$ groups on the two sides with $UV'\ge W$, the mean-square
budget for independent signed sums, and charge the full rectangular
matrix multiplication exponent for dimensions $U,D,V'$. With
$u=n^{-1}\log_2 U$, $v=n^{-1}\log_2 V'$, $d=n^{-1}\log_2D$ and
$g=(u+v)/2$, that exponent satisfies \cite{oai}
\[
 \omega(u,d,v)\ge\omega(g,d,g)
       =2g+\frac{(2d-g)_+^2}{4d}
       \ge \tfrac78(u+v)+\tfrac7{16}d .
\]
The first inequality follows by tensoring with the transposed shape.
The last is the tangent at $g=3d/2$, with $d=0$ understood by continuity.
We use this as a cost rule even when the actual matrices have structure.

\begin{proposition}\label{directprop}
The total charge in this model is at least $2^{T_{\rm pair}n-o(n)}$,
where
\[
 \nu=\frac7{47},\qquad \xi=\frac{47s^2}{80},\qquad
 T_{\rm pair}=\beta-\frac18\log_2\xi
 -\frac7{32}\log_2\frac{4465125}{4879681}
 +\frac38\log_2(1-\nu^2)=0.40850007966\ldots .
\]
\end{proposition}
\begin{proof}
For a test with $W<\infty$ the measure $m$ is finite. Let $K$ have kernel
$\mathbf1_E F/|F|$ on $E$ and zero elsewhere, with input and output
measures $\lambda',\lambda$. For an operator $B$ write $\|B\|_{S_j}$
for the $\ell_j$ norm of its singular values. By Schatten H\"older and
the rank bound,
\begin{equation}\label{directsch}
 \tau m\le |\ip{F}{K}_{L^2}|
    \le \|F\|_{S_{4/3}}\|K\|_{S_4}
    \le D^{1/4}\|F\|_2\|K\|_{S_4}.
\end{equation}
Expanding $\operatorname{tr}((KK^*)^2)$ and taking absolute values
bounds $\|K\|_{S_4}^4$ by the integral of the four edge indicators
around a cycle with alternating measures $\lambda,\lambda',\lambda,\lambda'$.
We claim that
\begin{equation}\label{directcycle}
 \|K\|_{S_4}^4\le 2^{Ln+o(n)}m^{12/7},
 \qquad L=\tfrac27\log_2\xi+\tfrac12\log_2\det\Sigma
                        -\tfrac67\log_2(1-\nu^2),
\end{equation}
where $\Sigma$ has diagonal entries $1$, edge entries $\nu$ and opposite
entries $2/47$. The eigenvalues of $47\Sigma$ are $63$, $45$, $45$ and $35$.

Consider a Gaussian four-tuple with covariance $(\xi/n)\Sigma\otimes I_n$.
Let $L_4$ and $L_2$ be the densities of the tuple and of one adjacent
pair with respect to $\mu^4$ and $\mu^2$. In each edge $e$ order the
odd vertex before the even one, and denote the edge pair by $X_e$.
Let $C$ be the adjacency matrix of the cycle and $c=3/7$. Direct
calculation gives
\[
 \Sigma^{-1}-c\,\frac{2I_4-\nu C}{1-\nu^2}
                   =\frac{47}{560}(2I_4-C)\succeq0 .
\]
Consequently the Gaussian Brascamp--Lieb inequality gives
$\E\prod_e h_e(X_e)^c\le\prod_e(\E h_e(X_e))^c$ for nonnegative $h_e$.
For completeness, whiten the tuple and each edge. The resulting maps
$B_e$ from standard Gaussian inputs to standard Gaussian pairs satisfy
$B_eB_e^\top=I$ and $\sum_e cB_e^\top B_e\preceq I$ by the displayed
identity. For Gaussian convolution $P_t$ of variance $t$ set
$G_t(x)=\prod_e(P_t h_e(B_e x))^c$ in these coordinates.
Then $(\partial_t-\Delta/2)G_t\ge0$, since
$\|\sum_e c B_e^\top w_e\|^2\le\sum_e c\|w_e\|^2$ for the log gradients
$w_e$ of the factors before exponentiation. Thus $P_{1-t}G_t(0)$
increases from the left to the right side. Approximation extends this
calculation from smooth positive bounded functions to the stated case.

Take $h_e(x,y)=\mathbf1_E(x,y)p(x)q(y)/L_2(x,y)$.
The right side equals $m^{12/7}$. On the left each vertex weight occurs
with exponent $2c=6/7$ and so dominates the corresponding list weight.
The remaining density ratio is
\[
 \frac{L_4}{\prod_e L_2(X_e)^c}
 =\left[V(1)\Big(\frac{n}{2\pi\xi}\Big)^{n/2}\right]^{4/7}
 \frac{(1-\nu^2)^{6n/7}}{(\det\Sigma)^{n/2}}
 \exp\left(-\frac{47n}{1120\xi}
                      \sum_{(i,j)\ {\rm edge}}\|X_i-X_j\|^2\right).
\]
Each of the four distances is at most $s$. Stirling's formula and the
choice of $\xi$ therefore lower-bound the ratio by $2^{-Ln-o(n)}$,
proving \eqn{directcycle}. Substitution in \eqn{directsch} gives
\[
             \frac{m}{\mu(A)}
       \le 2^{-(\beta-7L/16)n+o(n)}D^{7/16}W^{7/8}.
\]
All subexponential factors are independent of the test. Sum and use
$\det\Sigma=4465125/4879681$.
\qed\end{proof}

The same calculation permits $s$ to vary by a factor $1+o(1)$ and
any target shell with outer radius $s$ and volume $2^{\beta n+o(n)}V(1)$.
The result concerns the stated charge and representation measure.
It does not bound the cost of locating one prescribed lattice point.
It leaves open the use of a smaller noise estimate on actual lattice
pairs, detection on a sphere with no shell thickness, joint computation
across tests and products evaluated only at selected entries.

\section{A conditional improvement using equal-colour correlations}\label{sec:colors}
The ordinary FFT spends one Fourier output per hash value. We can
raise the total number of hash values and ask for a smaller set of quadratic
statistics. The following reduction quantifies the cost needed to benefit
from this change. We do not know how to achieve that cost.

\subsection{The computational question}
Let $P$ and $q$ be distinct primes of exponents $H_0=0.39561$ and $a$,
respectively. Given sparse arrays $X,Y$ on $\Z_P\times\Z_q$, compute
\begin{equation}\label{color}
         Z_j=\sum_{k\in\Z_q}\sum_{l\in\Z_P}
                      X_{l+j,k}\overline{Y_{l,k}}\qquad(j\in\Z_P).
\end{equation}
All coefficients are complex dyadics with polynomial bit length.
We only need the sum over colours $k$. One can equivalently use integer
coefficients or binary arrays by separating real and imaginary parts,
clearing denominators, and expanding bit planes. We count the cost of
preaggregating repeated positions. Suppose the arrays have at most
$2^{(c+10^{-6})n}$ occupied entries each, for the $c$ specified below.

\begin{theorem}[Conditional reduction]\label{colorclaim}
For any row of Table~\ref{tab:colors}, assume \eqn{color} can be computed
exactly in time $Pq^\eta 2^{o(n)}\poly(B)$, deterministically or with bounded
error. Then randomized classical exact SVP has worst-case time
$2^{Tn+o(n)}\poly(B)$ with success probability at least $2/3$, for the
$T$ in that row.
\end{theorem}

\begin{table}[htbp]
\caption{Conditional time exponents. The inputs $z,a,\eta$ are exact.
The entries for $c$ and $J(c)$ are rounded. None of the three correlation
costs is proved here.}\label{tab:colors}
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$z$ & $a$ & $c$ & $J(c)$ & Assumed $\eta$ & $T=H_0+a\eta$\\
\midrule
0.435 &0.13580 &0.37759235 &0.39552603 &0 &0.395610\\
0.454 &0.07940 &0.38286924 &0.39940264 &0.05 &0.399580\\
0.465 &0.05214 &0.39014766 &0.40483127 &0.20 &0.406038\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Use the initial lattice $M$ of Section 5 with a correct length guess $R$.
Fix one shortest vector $v$ of $L$. Choose independent nonzero linear
forms $h_1,h_2$ modulo $P,q$ as in Section~\ref{sec:hash}, and set
$D=(\ker h_1\cap\ker h_2)^*$. The total modulus exponent and the child
exponent now satisfy
\[
 \tau=H_0+a,\qquad c=H_0+a+\log_2(\e z)-m_0,\qquad
                   2(c-d(z))-a>0.00011 .
\]
The three rows are within the ranges of Sections 6 and 7. Use their
sieve to list the dual shell at $U=zn/(2\pi R)$ on two translates with
independent shifts $u,u'$ uniform modulo $M^*$. Both use the same hash.
Markov's inequality and tiling give the required size cap with probability
$1-o(1)$. The expected sieve cost exponent is $J(c)$ on the good lattice
event.

\paragraph{The statistic.}
Choose representatives $a_1,a_2\in M^*$ for the two forms.
Label a dual input by $(l,k)$ when $y-u$ is congruent to
$la_1/P+ka_2/q$ modulo $M^*$. Let $X_{l,k}$ sum the vector weights
$\det(M^*)\mathbf f(y)/(Pq)$ at that label in the first list. Let $Y_{l,k}$
use the scalar weight at the second shift. With the negative sign in
\eqn{hash}, their unnormalized two-dimensional DFTs would give
$\mathbf B_{b,\nu}(u)$ and $B^{(0)}_{b,\nu}(u')$ respectively. Instead
compute \eqn{color} componentwise. Orthogonality in the second coordinate
gives
\begin{equation}\label{cross}
 \mathbf C_b=\sum_{\nu\in\Z_q}
       \mathbf B_{b,\nu}(u)\overline{B^{(0)}_{b,\nu}(u')}
             =q\sum_{j\in\Z_P}Z_j\ex(-bj/P).
\end{equation}
The second expression needs only a length-$P$ transform after the
correlations. In bucket $b=h_1(v)$ the term indexed by $(v,v)$ equals
\[
   |K(v)|^2(1,v/R)\ex(\ip{v}{u-u'}).
\]
Its scalar magnitude is $2^{-d(z)n+o(n)}$. Put
$W_x=(1+\norm{x}^2/R^2)|K(x)|^2$. By Parseval in the independent
variables $u,u'$, the expected squared norm of all other terms together,
for fixed hash, is at most
\begin{equation}\label{pairnoise}
  \sum_{\substack{x,y\in M,\ (x,y)\ne(v,v)\\
               h_1(x)=h_1(y)=h_1(v),\ h_2(x)=h_2(y)}} W_x W_y .
\end{equation}
Indeed, for each pair the squared coefficient is $W_x|K(y)|^2$.
The two series are in separate variables, so their product is an
$L^2$ tensor product. Reusing the same shift would invalidate this step.

\paragraph{Two energy estimates.}
Write $d=d(z)$, $\delta=10^{-7}$ and $\xi=10^{-6}$. With high probability
$M$ is controlled and
\begin{align}
 E_2&=\sum_{x\in M}W_x\ \le\ 2^{(\tau-c+\delta)n},\notag\\
 E_4&=\sum_{\norm{x}>R,\ x\in M}W_x^2\
                   \le\ 2^{(m_0-2d+\delta)n}. \label{fourth}
\end{align}
The first estimate is the initial energy calculation of Section 5. For
the second, partition $r=\norm{x}/R>1$ into shells of ratio $1+1/n$.
Use the expected cumulative count from Section 5. For $1\le r\le0.499/z$
the exponent after subtracting $m_0$ is bounded by
$\log_2 r-2d(zr)+o(1)$ by positive radial averaging. Its derivative in
$\log_2 r$, ignoring the $o(1)$, equals $2s(zr)-1<0$ since
$z>\sqrt3/4$. On the rest use \eqn{gradtail}. The exponent there starts at
\[
              \log_2(0.499/z)-2\log_2(\e\cdot0.499)<-2d
\]
for each row and decreases with slope $-1$. Sum the geometric tail and
apply Markov's inequality.

\paragraph{Exceptional residues.}
Call $x$ long if $\norm{x}>2^{\xi n}R$. Uniformly for any coset of $p_iM$,
$p_i\in\{P,q\}$, its long points have total $W$-mass $2^{-\Omega(n^2)}$.
Indeed in a dyadic shell $r\in[A,2A)$ with $A=2^{\xi n+j}$ the count is
at most $(1+n^{O(1)} A/p_i)^n$ by control and packing. Multiply by
$\poly(n)(\e z A)^{-n}\min(1,(zA)^{-1})$ and sum over $j\ge0$. This
estimate still holds for the union of the $P$ classes lying on any
affine line modulo $P$.

Except with probability $o(1)$ no $x\ne v$ with $\norm{x}\le R$ shares
$h_1(v)$. The expected count divided by $P$ is at most
$2^{(m_0-H_0)n+o(n)}$ and nonzero offsets in $PM$ are too long on a
controlled lattice. Denote this isolation event by $\mathcal I$.
We bound the expectation of \eqn{pairnoise} times $\mathbf1_{\mathcal I}$.
Consequently any index other than $v$ may be restricted to norm above $R$.
All collision probabilities used as upper bounds below are unconditional
over the forms for fixed $M$.

If $x-v$ or $y-v$ belongs to $PM\setminus\{0\}$, its point is long.
If $x-y\in qM\setminus\{0\}$, at least one of the two points is long.
For the latter case fix the other point and use its coset modulo $qM$.
The preceding tail bound times $O(E_2)$ disposes of all these terms.

\paragraph{Remaining pairs.}
For pairs containing $v$, the other point must match both forms. The
contribution is at most $2W_v E_2/(Pq)$. For pairs avoiding $v$ with
offsets linearly independent modulo $P$, the simultaneous probability
is at most $P^{-2}q^{-1}$ by counting nonzero forms. Their contribution
is at most $E_2^2/(P^2q)$.

Finally group the nonzero offsets modulo $P$ by their projective lines.
Pairs within a group include the diagonal. If either point is long, the
affine-line tail bound times $2E_2$ applies. All remaining points of one
group lie on a single real affine line through $v$. Indeed two independent
real offsets would span a parallelogram of area at most
$4\cdot2^{2\xi n}R^2$. Its area would also be at least
$P(\sqrt3/2)\lambda_1(M)^2$. To see this, express the offsets in a basis
of the saturated planar sublattice. The basis extends to one of $M$,
so the determinant of their two coordinate columns is divisible by $P$,
and the planar lattice has covolume at least
$(\sqrt3/2)\lambda_1(M)^2$. This contradicts control for large $n$.
Spacing now gives at most $n^{O(1)}2^{\xi n}$ points per group. The
primary collision probability is at most $1/P$. Apply Cauchy--Schwarz
within each group and sum to get $n^{O(1)}2^{\xi n}E_4/P$.

The respective exponents of these three contributions are bounded by
\[
        -d-c+\delta,\qquad a-2c+2\delta,\qquad
        -2d+m_0+\xi+\delta-H_0 ,
\]
up to $o(1)$. Each is strictly below $-2d$. Markov's inequality yields
exponentially small relative error in \eqn{cross} with probability
$1-o(1)$, including the loss for failure of isolation. Apply the same
coordinate ratios, dual rounding and verification as in Section 3.

\paragraph{Cost.}
The algorithm uses two terminal sieves, $n+1$ calls to \eqn{color}
and $n+1$ ordinary transforms. Amplify any randomized correlation
subroutine by repetition and majority. Round its inputs to polynomially
many bits as in Section 8. Products and sums of exponentially many terms
of polynomial bit length allow exponentially small absolute error by
increasing the precision polynomially. The resulting time exponent is
$\max\{J(c),H_0+a\eta\}$. This proves the claim with the cutoffs of
Section 8 adjusted to these budgets.
\qed\end{proof}

\paragraph{What remains open.}
One ordinary FFT per colour gives $\eta=1$. Enumerating all pairs within
each colour can also be too expensive. The additive approximation result
of Uznański \cite{uznanski} gives a different guarantee. Applying such a
bound to individual $Z_j$ requires a further analysis of the transformed
error in \eqn{cross}. In particular the proof needs accuracy at a hidden
frequency correlated with the input. Table~\ref{tab:colors} is a set of
algorithmic targets.

\subsection{An approximate single-input problem suffices}\label{sec:power}
For the middle row of Table~\ref{tab:colors}, consider a multiset of
at most $2^{0.38288n}$ labelled positions $(l,k)\in\Z_P\times\Z_q$.
Write $A_{lk}$ for their multiplicities. The output consists of $P$
estimates of the real numbers
\begin{equation}\label{power}
             L_b(A)=\sum_{k\in\Z_q}
                \left|\sum_{l\in\Z_P}A_{lk}\ex(-bl/P)\right|^2 .
\end{equation}
For every fixed input and each $b$ separately, ask for additive error at most
$2^{0.34320n}$ with probability at least $0.6$. A time exponent of
$0.39958$ for this task would give the same exponent for SVP.

To prove this claim, rescale both arrays in \eqn{cross} by
\[
             N=\frac{Pq\,\vol(\AAa_U)}{\det(M^*)}
                        =2^{cn+o(n)} .
\]
Each individual record now has entries of polynomial magnitude. Before
aggregation, split each entry into signed binary digits of its real and
imaginary parts, keeping polynomially many fractional digits. Every pair
of bit planes gives two nonnegative multisets $A,D'$ of size at most
$2^{(c+10^{-6})n}$ each. Even their union fits the stated input bound.
The sum of absolute recombination factors is polynomial in $n$.

Let $F_b(A,D')$ denote the inner product of the two colour vectors in
\eqn{power}, conjugating the second. Its real part is
$(L_b(A+D')-L_b(A)-L_b(D'))/2$. A cyclic shift of the first input
by $t$ multiplies $F_b$ by $\ex(-bt/P)$. For every fixed $b\ne0$, one of
$O(n)$ random shifts has $|\sin(2\pi bt/P)|\ge1/2$ with high probability.
The corresponding second real part recovers the imaginary part with
constant error amplification. At $b=0$ the product is real. Take medians
of independent estimates for each power before combining. A union bound
over polynomially many measurements at $b=h_1(v)$ suffices, since the
subroutine takes fresh coins after the lists and hash are fixed.

By \eqn{cross} the final rescaling factor is $q/N^2$. The available
unnormalized signal exponent is
\[
           2c-a-d(z)=0.3432453700\ldots>0.34320 .
\]
This leaves exponential relative precision for coordinate rounding.
A sufficient alternative for estimating the circular correlation of two
bit planes is an error vector $e$ with
$\E[ee^*]\preceq 2^{2\cdot0.14540n}I$ conditional on the input. Indeed
the squared norm of an unnormalized Fourier row is $P$, and
$0.14540+H_0/2=0.343205<2c-a-d(z)$. Markov's inequality then suffices
directly at the target. This last criterion controls correlations of the
errors across positions, which a marginal additive guarantee need not do.

\subsection{A limitation of linear compression of colours}
Here is one obstruction to obtaining that approximation. It holds on the
actual random lattices of the reduction. Use the scalar channels in
\eqn{cross} and replace the identity pairing after the Fourier transform over colours
by a complex matrix $A$ of rank $r_A$. Thus the estimate uses
\[
 \sum_{\nu,\nu'} A_{\nu,\nu'} B^{(0)}_{b,\nu}(u)
                    \overline{B^{(0)}_{b,\nu'}(u')}.
\]
Allow $A$ to depend on $M$, both hashes and $b$, independently of the two
shifts. Normalize it so that $|A_{\nu,\nu}|\ge1$ for a fixed positive
fraction of the colours. Consider the budget in which the squared noise
must be at most $2^{-2d(z)n+o(n)}$ in expectation over the shifts. This
is the scale of a unit diagonal signal.

\begin{proposition}\label{rank}
With probability $1-o(1)$ over $M$ and the hashes, at $b=h_1(v)$ every
such matrix satisfying this noise budget has
\[
              r_A\ge 2^{2(a+d(z)-c)n-o(n)} .
\]
In the middle row this requires a rank exponent at least $0.0792477$,
compared with a colour exponent of $0.07940$.
\end{proposition}

\begin{proof}
Put $e_x=|K(x)|^2$ and restrict attention to the set
\[
 \mathcal W=\{x\in M:0.495/z\le\norm{x}/R\le2^{\xi n},
                               \ x\notin\R v\},\qquad \xi=10^{-6}.
\]
With high probability the mass $E_0=\sum_{\mathcal W}e_x$ is at least
$2^{(\tau-c)n-o(n)}$. Indeed by periodizing $f$ over $M^*$, Parseval
and nonnegativity give
\[
 \sum_{x\in M}e_x=\frac1{\det M}\sum_{w\in M^*}
                \int f(y) f(y+w)\,dy
           \ge\frac1{\det M\cdot\vol(\AAa_U)} .
\]
For $z\norm{x}/R<1/4$ use the expected count of Section 5 with $e_x\le1$,
including a separate unit contribution at zero. From $1/4$ to $0.495$
the exponent in that annular sum is at most $\tau-c$ minus
$d(0.495)-\log_2(0.495\e)>0$ by \eqn{penalty}.
Above $2^{\xi n}R$ the last factor in \eqn{gradtail} saves
$2^{-\xi n+o(n)}$ in expectation. Markov's inequality bounds all losses.
The line $\R v$ removes at most $2^{\xi n+o(n)}$ points below the cutoff
by control, and $\tau-c>\xi$.
On $\mathcal W$ we also have $\max e_x\le 2^{-d(0.495)n+o(n)}$ by
positive radial averaging up to $0.499$ and \eqn{gradtail} thereafter.

Now put
\[
 S_\nu=\sum_{\substack{x\in\mathcal W\\ h_1(x)=h_1(v),\,h_2(x)=\nu}}e_x .
\]
For any two or three of $v,x,y$ under consideration, real independence
implies independence modulo both primes. Indeed a rank drop modulo a
prime would force the volume of their parallelepiped to be at least that
prime times the covolume of the saturated sublattice. In dimension
$j\le3$ the latter is $\gg\lambda_1(M)^j$ by packing, whereas the volume
is at most $2^{j\xi n}R^j$. This is impossible by control.

Conditional on such an $M$, therefore,
$\E S_\nu=(1+o(1))E_0/(Pq)$ uniformly in $\nu$. For real independent
triples $v,x,y$ the joint probability is at most $(1+o(1))/(Pq)^2$.
These formulae follow by sampling unrestricted uniform forms and then
excluding the zero form, whose probability is superexponentially small.
For each fixed $x$, the plane spanned by $v,x$ contains at most
$2^{2\xi n+o(n)}$ points under the cutoff. The remaining second-moment
contribution, including $x=y$, is thus at most
\[
           \frac{E_0}{Pq}\,2^{(2\xi-d(0.495))n+o(n)}
                       =o\big((E_0/(Pq))^2\big)
\]
because $c+2\xi<d(0.495)$. Chebyshev and Markov imply that with high
probability a set $G$ of $(1-o(1))q$ colours satisfies
$S_\nu\ge E_0/(2Pq)$.

For every matrix as above, the principal submatrix $A_G$ has sum of
absolute diagonal entries $\Omega(q)$. Multiplying its rows by phases
and bounding the trace by the sum of singular values gives
$\|A_G\|_F^2\gg q^2/r_A$. Parseval in $u,u'$ shows that pairs
from $\mathcal W^2$ alone contribute at least
\[
             \sum_{\nu,\nu'\in G}|A_{\nu,\nu'}|^2 S_\nu S_{\nu'}
                 \ \ge\ 2^{-2cn-o(n)}q^2/r_A
\]
to the expected squared noise. Compare this with the stated budget.
\qed\end{proof}
This rules out a fast implementation by a small number of rank-one
projections with this normalization and second-moment guarantee.
The argument leaves open algorithms that use the observed shifts,
compute many projections together, or rely on another error criterion.

\subsection{An implication for exact Hamming distances}\label{sec:hamming}
Even the approximate multiset problem in Section~\ref{sec:power} has a
consequence outside SVP. For comparison, Chan et al.~\cite[Theorem 1.2]{cjwx}
give a Las Vegas algorithm taking $O(N^{3/2})$ time with high probability
for a pattern of length $N$ and a text of length $2N$.

\begin{proposition}\label{prop:hamming}
The $0.39958$ multiset power assumption implies a randomized algorithm
computing all exact text-to-pattern Hamming distances for these lengths
in $O(N^{1.4047})$ time with high probability.
\end{proposition}
\begin{proof}
Choose $n$ so that $P\ge 12N$ and $N=2^{0.39561n+o(n)}$.
Count matches at each shift. For symbols occurring at most
$F=2^{0.16009n}$ times in total, enumerate all matching pairs in
$O(NF)$ time. For each symbol occurring more than $S=2^{0.23949n}$
times, use a separate FFT. Pack the remaining symbols greedily into
groups with at most $S$ occurrences each. There are $O(N/S+1)$ groups
since successive groups together exceed $S$. Each contains at most
$S/F=2^{0.07940n}\le q$ symbols.

In one group give each symbol its own colour. Keep pattern positions
unchanged and increase text positions by $4N$, using zero-based indices.
Repeat each occurrence $R=\lfloor 2^{0.14339n}\rfloor$ times, so
$RS\le 2^{0.38288n}$. The inverse DFT of \eqn{power} divided by $R^2$
counts ordered equal-colour pairs by cyclic difference. Differences in
$[3N,6N)$ come only from text minus pattern and include every desired shift.

Take medians of $O(n)$ independent oracle calls to obtain simultaneous
error at most $2^{0.34320n}$ at every frequency with high probability.
By Parseval the total squared error after inversion and division is at most
\[
             2^{2\cdot0.34320n}/R^4=2^{0.11284n+o(n)} .
\]
Thus rounding leaves at most $K=\lceil 2^{0.113n}\rceil$ errors on the
selected interval for large $n$. Polynomial precision suffices.

To correct them, choose a fresh random prime $p\in[Kn^3,2Kn^3]$.
Fold the original, unreplicated text and pattern positions modulo $p$, retaining the $4N$ offset, and compute their
exact cross-correlation with one FFT convolution per colour. Subtract
the rounded counts folded modulo $p$. Each residue now holds the sum of
the corrections in that class. For each fixed index at most $K$ other
errors can interfere, and each nonzero index difference has $O(n)$ prime
divisors. By prime density the probability of interference is $O(1/n)$.
Taking medians over $O(n)$ primes corrects all entries with high probability.
The constants in both repetitions can cover all groups by a union bound.

Each repair costs $(P+qp)2^{o(n)}$, below the oracle budget. As
$0.39958-0.23949=0.16009$, the total cost is
$N^{1+0.16009/0.39561+o(1)}=O(N^{1.4047})$.
\qed\end{proof}

This is an implication of the multiset assumption for the equal-colour
approach. It does not apply directly to Definition~\ref{fixed}, whose
output omits numerical coefficient estimates.

\subsection{Restricted convolutions of higher order}\label{sec:kpower}
The two-list calculation extends to a fixed number $k\ge2$ of lists.
The extension trades a higher convolution order for a smaller required
saving in the cost of processing colours.

Let $P,q$ be distinct primes of exponents $H,a>0$ and let $\tau=H+a$.
On $\Z_P\times\Z_q$ multiply $k$ arrays by cyclic convolution and
request only
\begin{equation}\label{eq:kpower}
         Z_j=(A_1*\cdots*A_k)_{j,0},\qquad j\in\Z_P .
\end{equation}
These are the coefficients at multiples of $q$ up to permutation in
the cyclic group of order $Pq$. At $k=2$ this includes \eqn{color}
after reversing and conjugating the second array. We assume exact
evaluation on complex dyadic data of polynomial bit length, with
bounded error probability. We need at most $2^{0.396n}$ input records
in total. By polarization, it suffices to handle powers of one array.
Indeed the alternating sum of the $k$th convolution powers of
$\sum_{i\in I}A_i$ over $I\subseteq\{1,\ldots,k\}$, with signs
$(-1)^{k-|I|}$, equals $k!$ times the required product.

\begin{proposition}\label{prop:kpower}
Suppose \eqn{eq:kpower} costs $Pq^\eta 2^{o(n)}\poly(B)$ with $\eta\ge0$.
Use a fixed decreasing schedule from $m_0\in(\beta,0.395600]$ to $0.3776$,
with $0.4064<\tau<0.42$. At every step from $m$ to $c$ suppose
\begin{equation}\label{eq:kslack}
 z=2^{m+c-\tau}/\e\in[0.46,0.481],\qquad
                  H>m,\qquad k(c-d(z))>a .
\end{equation}
Then randomized classical exact SVP has time exponent $H+\eta a$.
\end{proposition}

\begin{proof}
Use the taper of Section~\ref{sec:poly}. At a call with shift $t$,
choose the same two independent linear hashes as in \eqn{cross}.
Use $k$ independent shifts $u_i$ uniform modulo $M^*$ for the $k$
child lists on the same dual lattice. Denote the scalar transform at
shift $u_i$ by $B_{b,\nu}(u_i)$ and the vector version, including
the scalar, by $\mathbf B_{b,\nu}(u_i)$. Compute
\[
  \mathbf C_b=\sum_{\nu\in\Z_q}\mathbf B_{b,\nu}(u_1)
                             \prod_{i=2}^k B_{b,\nu}(u_i)
               = q\sum_{j\in\Z_P} Z_j\ex(-bj/P) .
\]
Here \eqn{eq:kpower} is applied componentwise to the labelled inputs
of \eqn{hash} with normalization $1/(Pq)$ included. The equality
follows by character orthogonality. We only evaluate the last expression.

Fix a requested point $v=t+\ell_v$ and put $b=h_1(\ell_v)$.
The tuple $(v,\ldots,v)$ contributes
\[
      K_*(v)^k(1,v/R)\ex\Big(\Big\langle\ell_v,\sum_i u_i\Big\rangle\Big).
\]
Its squared scalar amplitude is $2^{-kdn+o(n)}$, writing $d=d(z)$.
Put $W_x=(1+\norm{x}^2/R^2)|K_*(x)|^2$ for $x=t+\ell\in t+M$.
We may truncate at $\norm{x}/R=2^{\sqrt n}$ by the absolute tail bound
in Section~\ref{sec:poly}, since $k$ is fixed and each retained
sum of absolute values is $2^{O(n\log n)}$. Below $n^C R$ use
packing directly.
Above it use $|K_*(x)|\le n^{O(n)}(\norm{x}/R)^{-2n}$ and choose $C$
sufficiently large.

\paragraph{Moments before hashing.}
With arbitrarily small fixed slack in the exponents, the following
bounds hold with high probability before choosing the current hashes,
simultaneously for all requested points:
\[
 \#\{x:\norm{x}\le R\}\le 2^{mn},\qquad
 \sum_x W_x\le 2^{(\tau-c)n},\qquad
 \sum_{\norm x>R}W_x^k\le 2^{(m-kd)n}.
\]
Here and below such slack means that the right side may be multiplied
by $2^{\delta n}$ for any fixed $\delta>0$.
Use Section 5 at the root and tiling for each uniform noninitial shift,
then Markov. For the middle estimate use \eqn{shift} and the energy
calculation in Section~\ref{sec:poly}. For the last, set $r=\norm{x}/R$.
For $1\le r\le0.499/z$ the exponent after subtracting $m$ on annuli
of ratio $1+1/n$ is at most $\log_2 r-kd(zr)+o(1)$.
It decreases since $1-s(zr)>1/2$. For the rest use \eqn{polybound}.
The exponent starts below $-kd$ because
$\log_2(0.499/z)-k\log_2(0.499\e)<-kd(z)$ throughout the stated range.
For example, the difference after adding $kd(z)$ increases in $z$
and is negative at $0.481$ even for $k=2$. The remaining tail decreases
with slope $1-k$ in $\log_2 r$.

\paragraph{Two stages of hashing.}
Apart from exponentially small probability, no other point of norm
at most $R$ shares $b$, since $H>m$. For points of norm above $R$
sharing $b$, write $E_b$ and $M_b$ for the sums of $W_x$ and $W_x^k$.
With exponentially small failure, allowing arbitrarily small additional
slack, we have
\[
             E_b\le 2^{(a-c)n},\qquad M_b\le2^{(m-H-kd)n}.
\]
Indeed each nonzero offset from $\ell_v$ collides with probability
at most $1/P$ by the coordinate box bound of Section~\ref{sec:poly}.
Apply Markov for this fixed target.

Split $E_b$ into sums $E_{b,\nu}$ by the second hash. Conditional on the
first hash,
\begin{equation}\label{eq:kocc}
    \E_{h_2}\sum_\nu E_{b,\nu}^k
     \le 2^{o(n)}(M_b+q^{1-k}E_b^k)+2^{-\Omega(n^2)} .
\end{equation}
To see this, discard weights below $2^{-n^2}$, negligible by the box
size. There are polynomially many dyadic weight classes. For a class
of $L$ points, the expected sum of the $k$th powers of its unweighted
bucket sizes is at most
\[
    2^{o(n)}\sum_{j=0}^{k-1} L^{j+1}q^{-j}
            \le 2^{o(n)}(L+q^{1-k}L^k).
\]
In fact a tuple of affine rank $j$ has $j+1$ basis points.
The remaining points of its affine span in the box have at most
$2^{o(n)}$ choices by projecting injectively to $j$ coordinates.
A fixed nonzero minor remains nonzero modulo $q$, giving probability
at most $q^{-j}$ for a common hash. Multiply by the $k$th power
of the upper weight in each class and combine by H\"older.

Up to slack, the two exponents in \eqn{eq:kocc} are $m-H-kd$ and $a-kc$,
both strictly below $-kd$ by \eqn{eq:kslack}. Choosing slack small enough
and applying Markov shows that $\sum_\nu E_{b,\nu}^k\le2^{(-kd-\delta')n}$
for some $\delta'>0$ with exponentially small failure.
For fixed good hashes, Parseval in the $k$ independent shifts bounds
the mean squared error from tuples avoiding $v$ by this sum.
Tuples with $j$ other points and $k-j$ copies of $v$, $1\le j<k$,
contribute at most
$\binom kj W_v^{k-j}(\max_\nu E_{b,\nu})^j$.
These terms also have exponential slack. Markov gives exponentially
small relative error with exponentially small failure probability.
Use the coordinate ratios and rounding of Section 3, decreasing the
denominator cutoff to $2^{-kn}$.

\paragraph{Recursion.}
The per-target probability statement uses ideal child lists and
conditions only on a good input to the call. Repeat independently a
sufficiently large fixed number of times for the union bound of
Section 8. Expose the resulting finite tree in advance. Siblings
share a lattice but have marginally uniform shifts, so all input
moment estimates and the control and terminal variance bounds hold
simultaneously with probability $1-o(1)$. Tiling and Markov give the
input-size cap since $c<0.395600$ and $k$ is fixed.
Amplify the product routine, apply cutoffs, and argue from the leaves
upwards as in Section 8. Polynomially many guard bits suffice since
all products have fixed order. The terminal time satisfies
$J(0.3776)<0.395532<\beta<H$.
\qed\end{proof}

\paragraph{Parameters.}
For example, use $H=0.396$ and eighteen steps of size $0.001$ from
$0.395600$. The following sufficient costs are conditional:
\[
\begin{array}{c|c|c|c}
 k & a & \eta & H+\eta a\\ \hline
 3 & 0.022 & 0.15 & 0.39930\\
 4 & 0.018 & 0.20 & 0.39960\\
 6 & 0.015 & 0.25 & 0.39975\\
 8 & 0.014 & 0.28 & 0.39992
\end{array}
\]
More generally, put $\alpha_*=1-\sqrt{1-4z_\beta^2}=0.7222735\ldots$.
For fixed $k$ a bound of the assumed form for all relevant prime
exponents would improve $T_*$ whenever
\[
                \eta<1-\frac{1}{k\alpha_*}.
\]
Indeed take $\tau=T_*+\delta$ and $a=A\delta$ with
$1/(1-\eta)<A<k\alpha_*$. Then $H=\tau-a>\beta+\delta^2$ and
$H+\eta a<T_*$ for sufficiently small fixed $\delta>0$.
Take $m_0=\beta+\delta^2$ and steps of size at most $\delta^2$.
The function $m-d(2^{2m-\tau}/\e)$ decreases over the schedule since
the argument exceeds $\sqrt3/4$. At $m_0$ it equals
$\alpha_*\delta+O(\delta^2)$ by Taylor expansion.
Replacing the child exponent $m$ by $c$ changes this by $O(\delta^2)$,
so \eqn{eq:kslack} holds. The order $k$ may be large but is fixed
before $n$ tends to infinity.

\paragraph{Why discarding Fourier products does not suffice.}
For $k\ge3$, consider exact algorithms for \eqn{eq:kpower} that first
apply separate linear maps to the inputs, then multiply corresponding
scalars and take linear combinations of the products. At least $Pq$
scalar products of $k$ factors are necessary, even for some sparse fixed
supports. This concerns that specific model of multilinear computation.

Indeed, put $N=Pq$ and $h=\lceil\sqrt N\rceil$.
In cyclic coordinates let the first two supports be $[0,h)\cap\Z$
and $\{0,h,\ldots,(h-1)h\}\bmod N$. Let the third be $[0,q)\cap\Z$
and all further supports $\{0\}$. These sizes fit the input bound.
Flatten the multilinear coefficient tensor into a matrix with rows
indexed by the first two input positions and columns indexed by all
other input positions and the requested output position. Every pair
sum modulo $N$ occurs. Rows with distinct pair sums have disjoint
supports, and every row is nonzero since the third summand can make
the total divisible by $q$. Thus the rank is $N$. Each product of
separate linear forms contributes at most one to this rank. This leaves
open algorithms with shared intermediate products or approximate answers.

\section{Reproducibility}
The companion script \texttt{verify\_fourier\_v4.py} uses interval
arithmetic to check the schedules and transfer constants.
The tests in \texttt{check\_gradient.py} compare blocked and direct
transforms, numerical quadrature and coordinate recovery.
The script \texttt{check\_hash.py} tests the moment expansion,
clipping and successive recovery in synthetic examples.
The script \texttt{check\_peaks.py} tests phase encoding and bit recovery.
The binary tests in \texttt{check\_binary.py} include the parity
moments, a shifted shell, reconstruction by absent responses, restricted XOR convolutions and the planted character identities. The scripts \texttt{check\_norms.py}, \texttt{check\_weak.py}
and \texttt{check\_powers.py} check the norm tradeoffs, the weak-bias
examples and the restricted product schedules, respectively.
The remaining scripts check the exact covariance identity in
Section~\ref{sec:direct}, equal-colour correlations and the sparse
error repair in Section~\ref{sec:hamming}.
These are numerical or finite checks. They do not establish the analytic
estimates or implement a faster reporting algorithm.

\end{document}